\documentclass[11pt,twoside,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[textwidth=15cm,textheight=24.129cm,centering,headheight=15pt,headsep=14pt]{geometry}
\usepackage{microtype,enumitem,needspace}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,linktoc=all,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp variation estimates for rough bilinear singular integrals},
pdfauthor={Ziming Wang},pdfsubject={Harmonic analysis}}
\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=(\roman*),leftmargin=2em}
\setlist[enumerate,2]{label=(\alph*)}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Sph}{\mathbb S^{2n-1}}
\newcommand{\V}{\dot V}
\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\M}{\mathcal M}
\newcommand{\op}{\operatorname}
\newcommand{\Sch}{\mathcal S}
\begin{document}

\title{\bfseries\Large Sharp variation estimates for rough bilinear singular integrals%
\footnotetext{
\endgraf
\textit{Key words and phrases.} Rough bilinear singular integral, variational inequality,
quadratic variation, Fourier multiplier, Orlicz space.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
We prove $r$-variation bounds for sharp truncations of rough bilinear singular integrals
with mean-zero angular part $\Omega\in L^q(\Sph)$ and radial factor of modulus at most one.
For $r>2$, $1<q\le\infty$ and $1<p_1,p_2<\infty$, the sharp condition is
$1/p=1/p_1+1/p_2<2-1/q$. The best uniform constant grows like
$\sqrt{\log(1/(r-2))}$ as $r\downarrow2$. For $p\ge1$ we also extend
Zeng's $L\log L$ estimate \cite[Theorem~1.1]{Z} to these radial factors.
In the stated $L^q$ range, quadratic variation for a homogeneous kernel is bounded
if and only if its multiplier vanishes on both coordinate axes.
For $p\ge1$ the optimal Young function under this cancellation grows like
$t\log t\sqrt{\log\log\log t}$ at infinity. Uniform quadratic bounds over radial
factors require both coordinate projections of the angular measure to vanish,
in which case the optimal growth is $t\log t$.
\end{minipage}
\end{center}
\tableofcontents

\section{Introduction}\label{s:intro}
\subsection{Background and motivation}
Let $n\ge1$ and let $\sigma$ denote surface measure on $\Sph$.
Given $\Omega\in L^1(\Sph)$ with $\int_{\Sph}\Omega\dd\sigma=0$ and
$h\in L^\infty(0,\infty)$, we consider the truncations
\begin{equation}\label{eq:kernel}
T_t^h(f,g)(x)=\int_{|u|>t}\frac{\Omega(u/|u|)}{|u|^{2n}}h(|u|)
f(x-y)g(x-z)\dd u,\quad t>0,
\end{equation}
where $u=(y,z)\in\R^n\times\R^n$ and $|u|=(|y|^2+|z|^2)^{1/2}$.
The inputs $f,g$ are initially Schwartz functions on $\R^n$.
We write $T_t=T_t^1$ and denote the corresponding principal value by $T_\Omega$.
In polar coordinates, with $\theta=(\theta_1,\theta_2)$, the increment over $0<a<b$ is
\begin{equation}\label{eq:inc}
T_a^h(f,g)(x)-T_b^h(f,g)(x)=
\int_a^b h(s)\int_{\Sph}\Omega(\theta)f(x-s\theta_1)g(x-s\theta_2)
\dd\sigma(\theta)\,\frac{ds}{s}.
\end{equation}

For homogeneous kernels Grafakos, He and Honz\'ik \cite{GHH} obtained the
$L^2\times L^2\to L^1$ estimate for $T_\Omega$ under the assumption
$\Omega\in L^2(\Sph)$, as well as estimates for other exponents by means of
a product wavelet decomposition. The multiplier criterion of Grafakos, He and
Slav\'ikov\'a \cite{GHS} allowed rougher angular data at this point.
Dosidis and Slav\'ikov\'a \cite{DS} determined the open range for multilinear
homogeneous singular integrals. In the bilinear case, for $1<q\le\infty$,
$1<p_1,p_2<\infty$ and $1/p=1/p_1+1/p_2$, their condition is
$1/p+1/q<2$. They also gave counterexamples on and beyond the boundary.
Park \cite{Park} proved the corresponding maximal truncation estimate in
the same range and obtained almost everywhere convergence.

When $p\ge1$, the power condition holds for every $q>1$. This raises the
question of the angular hypothesis at $q=1$. Dosidis, Park and Slav\'ikov\'a
\cite{DPS} proved boundedness of the principal value for angular functions in
$L(\log L)^A$ with $A\ge1+\max\{1/p_1,1/p_2,1/p'\}$, where $1/p'=1-1/p$.
Cen \cite[Corollary~1.4]{Cen} showed that $L\log L$ suffices for both the
principal value and the maximal truncation in the multilinear Banach range
and that the growth $t\log t$ is necessary for a uniform Orlicz bound.

A variational estimate controls the increments in \eqref{eq:inc} along a
chain of radii which may depend on $x$. The distinction between changes at
dyadic radii and changes within a single dyadic interval is fundamental in
the work of Jones, Seeger and Wright \cite{JSW}. For the bilinear family
$T_t$, Zeng \cite[Theorem~1.1]{Z} proved the $r$-variation estimate for
$r>2$, $p\ge1$ and $\Omega\in L\log L$. Since $L^q(\Sph)\subset L\log L(\Sph)$
for $q>1$, this includes the homogeneous $L^q$ estimate in the Banach range.
We consider the full range of Dosidis and Slav\'ikov\'a, including
$q/(2q-1)<p<1$ for finite $q$, and allow the radial factor in \eqref{eq:kernel}.
For $p<1$ Minkowski's integral inequality is unavailable in $L^p$.
We keep the frequency and radial subdivision
parameters fixed during interpolation and sum only after obtaining decay
in both parameters.

What happens at $r=2$? Fix a finite chain of radii and a ball $B$.
Choose $g$ equal to one on all translates $B-s\theta_2$ occurring in the
corresponding annuli. On $B$ the increments involve only the first input and the projection of
$\Omega\,d\sigma$ onto the first coordinate block. By modulating $f$ at
widely separated frequencies one can recover partial sums whose common
coefficient is the value of the multiplier on the first coordinate axis.
This gives a necessary condition for quadratic variation. To prove sufficiency we must exploit cancellation
between different radial shells, since the multiplier of an individual
shell may be nonzero on both axes.

The same test also determines how the norm grows as $r$ decreases to two.
We use a lower bound for the square variation of Gaussian partial sums
due to Qian \cite[Theorem~2.1]{Qian}, for which Lewko and Lewko
\cite[Theorem~1]{LL} obtained a precise asymptotic. Zorin-Kranich
\cite[Remark~1.3]{ZK} used this example in the martingale variation inequality.
A Gaussian test for sharp Hilbert truncations appears in Tseng \cite{Tseng}.
To test the angular condition when both axis values vanish, we add a spike
supported on a set of small surface measure to a smooth kernel and subtract
its mean. The correction cancels the axis values, yet its contribution to the
increments along a suitably chosen finite chain tends to zero.

\subsection{Main results}
For a scalar path $G$ on an ordered set $I$ and $1\le r<\infty$ define
$$
\V_I^r(G)=\sup_{\substack{t_0<\cdots<t_J,\ t_j\in I\\ J\ge1}}
\left(\sum_{j=1}^J |G(t_j)-G(t_{j-1})|^r\right)^{1/r}.
$$
If $I$ has fewer than two elements, we set $\V_I^r(G)=0$.
For an operator family the supremum is taken at each spatial point.
The subscript is omitted when $I=(0,\infty)$. We take $f\in L^{p_1}(\R^n)$ and $g\in L^{p_2}(\R^n)$,
where
\begin{equation}\label{eq:indices}
1<p_1,p_2<\infty,\quad \frac1p=\frac1{p_1}+\frac1{p_2}.
\end{equation}

For $p<1$ the notation $\|\cdot\|_p$ stands for the usual $L^p$ quasi-norm.
We write $\|F\|_{p,\infty}=\sup_{u>0}u|\{x:|F(x)|>u\}|^{1/p}$.
In the statements below all angular densities and measures have total mass zero.
Failure of a weak estimate for a fixed kernel means that no finite bound
holds even for smooth compactly supported inputs. In estimates uniform in
$h$ the supremum over $h$ is taken after the spatial norm.
Define
$$
\mathcal L(r)=\sqrt{\log(e+1/(r-2))},\quad 2<r<\infty .
$$
For $a>0$ and $0<b\le\infty$, $L^{a,b}$ denotes the Lorentz space
with quasi-norm $\|t^{1/a}F^*(t)\|_{L^b(dt/t)}$, where $F^*$ is the
decreasing rearrangement of $|F|$ relative to the underlying measure.

\begin{theorem}\label{t:general}
Let $2<r<\infty$ and $1<q\le\infty$. Suppose that
\begin{equation}\label{eq:range}
\frac1p+\frac1q<2 .
\end{equation}
Then for every $\Omega\in L^q(\Sph)$,
\begin{equation}\label{eq:full}
\sup_{\|h\|_\infty\le1}\|\V^r(T^h(f,g))\|_p
\lesssim_{n,p_1,p_2,q}\mathcal L(r)\|\Omega\|_q\|f\|_{p_1}\|g\|_{p_2}.
\end{equation}
The order of $\mathcal L(r)$ as $r\downarrow2$ is optimal, even for $h=1$
with a weak $L^p$ target and variation restricted to dyadic radii.

For finite $q$, \eqref{eq:range} is necessary for a uniform strong bound
in terms of $\|\Omega\|_q$, even for $h=1$, bounded angular densities
and smooth compactly supported inputs. More precisely, if $1/2<p<1$ and
$1/q_c=2-1/p$, no such strong bound holds with angular norm $L^{q_c,s}$
for any $p<s\le\infty$.
\end{theorem}

For $p\ge1$, Corollary~\ref{cor:banach} gives \eqref{eq:full} with
$\|\Omega\|_{L\log L}$ in place of $\|\Omega\|_q$ and the same dependence
on $r$. At the angular boundary for $p<1$, Section~\ref{s:extension}
gives an $L^{q_c}$ bound for the total variation within one shell. The
counterexample in Section~\ref{s:sharpq} uses a single truncation with
no upper cutoff. For instance, $q=2$ and $(p_1,p_2)=(6/5,4)$
give $p=12/13$, whereas the pair $(4/3,4/3)$ lies on the excluded line.
At the latter pair even $L^{2,1}$ does not suffice.

For $i=1,2$ let $\nu_i$ be the signed or complex measure on $\R^n$ given by
$$
\int_{\R^n} F\,d\nu_i=\int_{\Sph}F(\theta_i)\Omega(\theta)\dd\sigma(\theta)
$$
for all bounded Borel functions $F$. Write
\begin{equation}\label{eq:axes}
F_i(s,e)=\widehat{\nu_i}(se),\quad
m_i(e)=\int_0^\infty F_i(s,e)\,\frac{ds}{s},
\quad e\in\mathbb S^{n-1},\quad i=1,2 .
\end{equation}
For the angular classes in which we use \eqref{eq:axes}, the integrals in $ds/s$
converge absolutely after angular integration. In particular the values refer
to a specific representative of the multiplier. We distinguish the conditions
\begin{align}
m_1(e)=m_2(e)&=0\quad\text{for every }e\in\mathbb S^{n-1},\label{eq:zeroaxes}\\
\nu_1=\nu_2&=0\quad\text{as measures on }\R^n.\label{eq:zeroproj}
\end{align}
Condition \eqref{eq:zeroproj} implies \eqref{eq:zeroaxes}. The converse fails
even for smooth kernels, as shown in Section~\ref{s:example}.

For $h=1$ the quantities $m_1(e)$ and $m_2(e)$ equal $m(e,0)$ and
$m(0,e)$, respectively, for the continuous representative of the
principal-value multiplier constructed in Section~\ref{s:axes}.
Which of the two conditions is needed for quadratic variation depends
on whether the radial factor is fixed to be one or allowed to vary.

\begin{theorem}\label{t:main}
Let $\Omega\in L^q(\Sph)$, $1<q\le\infty$, and assume \eqref{eq:range}.
Then $\V^2 T$ is bounded from $L^{p_1}\times L^{p_2}$ to $L^p$ if and only if
\eqref{eq:zeroaxes} holds. In that case
$$
\|\V^2(T(f,g))\|_p\lesssim_{n,p_1,p_2,q}\|\Omega\|_q\|f\|_{p_1}\|g\|_{p_2} .
$$
If \eqref{eq:zeroaxes} fails, even the weak estimate on dyadic radii fails for
this kernel.
\end{theorem}

In fact, if $m_i(e)\ne0$ for some $i,e$, the dyadic weak operator norm
of $\V^r T$ is bounded below by $c|m_i(e)|\mathcal L(r)$ for $r$ sufficiently
close to two, by Proposition~\ref{l:obstruction}. As a simple example,
$\Omega(\theta)=(\theta_1)_1$ has mean zero and
$$
m_1(e_1)=-\frac{\pi i}{2}\int_{\Sph}|(\theta_1)_1|\dd\sigma(\theta)\ne0 .
$$
Oddness eliminates the cosine term and the bounded partial integrals
of $\sin s/s$ justify passage to the limit. For
$\Omega(\theta)=(\theta_1)_1(\theta_2)_1$, reflection in either block
gives \eqref{eq:zeroproj}.

We next consider the least angular integrability sufficient for a uniform
estimate on the class \eqref{eq:zeroaxes}. A finite Young function is a
nonzero nondecreasing convex function $\Phi$ on $[0,\infty)$ with $\Phi(0)=0$.
The Luxemburg norm on $L^\Phi(\Sph)$ is
$$
\|\Omega\|_{\Phi}=\inf\left\{c>0:\int_{\Sph}\Phi(|\Omega|/c)\dd\sigma\le1\right\}.
$$
Write $L\log L$ for the choice $t\log(e+t)$. Define
\begin{equation}\label{eq:young}
\Lambda(u)=\sqrt{\log\log(e^e+u)},\quad
\Phi_*(t)=\int_0^t\log(e+s)\Lambda(\log(e+s))\dd s .
\end{equation}
The function $\Phi_*$ is convex. Restriction to $[t/2,t]$ gives
$\Phi_*(t)\sim t\log t\sqrt{\log\log\log t}$ for large $t$, where $\sim$
denotes two-sided comparability.

\Needspace{8\baselineskip}
\begin{theorem}\label{t:sharp}
Suppose $p\ge1$.
\begin{enumerate}
\item For $\Omega\in L^{\Phi_*}$, boundedness of $\V^2 T$ is equivalent to
\eqref{eq:zeroaxes}. Under this condition,
$$
\|\V^2(T(f,g))\|_p\lesssim_{n,p_1,p_2}\|\Omega\|_{\Phi_*}\|f\|_{p_1}\|g\|_{p_2} .
$$
\item For a finite Young function $\Phi$, the uniform estimate
\begin{equation}\label{eq:orweak}
\|\V^2(T(f,g))\|_{p,\infty}\le C_\Phi\|\Omega\|_\Phi\|f\|_{p_1}\|g\|_{p_2}
\end{equation}
over all bounded mean-zero densities satisfying \eqref{eq:zeroaxes} holds
if and only if $\Phi(t)\gtrsim\Phi_*(t)$ for all sufficiently large $t$.
The same equivalence holds with $L^p$ as target.
\item There is a real $\Omega\in L\log L$ satisfying \eqref{eq:zeroaxes}
for which the weak quadratic estimate fails even on dyadic radii.
One such $\Omega$ works for every fixed pair in \eqref{eq:indices} with $p\ge1$.
\end{enumerate}
\end{theorem}

The difference between $L^{\Phi_*}$ and $L\log L$ comes from the length of
the frequency interval on which cancellation takes place. In the decomposition
of an angular layer of height $2^\ell$, the relevant interval has length
$N$ comparable to $\ell+1$. Its quadratic variation contributes a factor
$\Lambda(N)$ in addition to the factor $N$ in the estimate for the layer.
The product $N\Lambda(N)$ gives the growth of $\Phi_*(t)/t$ for $t$ of order
$2^\ell$. The lower bound in Section~\ref{s:lower} shows why this loss
persists even for a weak estimate.

If \eqref{eq:zeroproj} holds, the axis terms vanish at every radius and
the factor $\Lambda(N)$ disappears. Conversely, multiplication by $s^{i\tau}$
tests the Mellin transform of $F_i(\cdot,e)$ at frequency $\tau$.
This explains the stronger cancellation condition in the next theorem.

\begin{theorem}\label{t:radial}
Assume either $\Omega\in L^q$, $1<q\le\infty$, with \eqref{eq:range},
or $\Omega\in L\log L$ with $p\ge1$. In the respective cases set
$X=L^q$ or $X=L\log L$.
Uniform boundedness of $\V^2 T^h$ over $\|h\|_\infty\le1$ holds if and only if
\eqref{eq:zeroproj} holds. In that case
\begin{equation}\label{eq:radial}
\sup_{\|h\|_\infty\le1}\|\V^2(T^h(f,g))\|_p\lesssim\|\Omega\|_X\|f\|_{p_1}\|g\|_{p_2} .
\end{equation}
If \eqref{eq:zeroproj} fails, some fixed $h(s)=s^{i\tau}$ precludes even the
weak estimate on dyadic radii. For $p\ge1$ the angular growth $t\log t$ is
optimal among Young functions in \eqref{eq:radial}, even for the weak target
and $h=1$ on the class of bounded densities satisfying \eqref{eq:zeroproj}.
\end{theorem}

The necessity in Theorem~\ref{t:radial} concerns the full family of
radial factors. A single $h$ supported in $[1,2]$ gives a path of total
variation bounded by the positive integral over one shell, irrespective
of \eqref{eq:zeroproj}. See Section~\ref{s:extension}.

The two criteria also apply to certain angular measures singular with
respect to surface measure. Given a finite complex measure $\lambda$ of
mass zero on $\Sph$, define $T_t^h$ by the right-hand side of \eqref{eq:inc}
with $(a,b)=(t,\infty)$ and $d\lambda$ in place of $\Omega\,d\sigma$.
We make the same replacement in the definition of $\nu_i$.

\Needspace{9\baselineskip}
\begin{theorem}\label{t:frost}
Let $p\ge1$, $0<\delta<1/2$ and suppose that
\begin{equation}\label{eq:cap}
|\lambda|(B(\theta,s))\le A s^{2n-1-\delta}
\quad(\theta\in\Sph,\ 0<s\le1).
\end{equation}

Then $\V^2 T$ maps $L^{p_1}\times L^{p_2}$ to $L^p$ if and only if
\eqref{eq:zeroaxes} holds. The operators $\V^2 T^h$ are uniformly bounded
for $\|h\|_\infty\le1$ if and only if \eqref{eq:zeroproj} holds.
In either case the corresponding operator norm is at most
$C_{n,p_1,p_2,\delta} A$. If the indicated condition fails, the weak
estimate fails on dyadic radii for $h=1$ in the first case and for
some $h(s)=s^{i\tau}$ in the second.
\end{theorem}

\subsection{Organization}
Section~\ref{s:test} gives the Gaussian test for the two necessary
conditions. In Section~\ref{s:shell} we separate the input frequencies
and estimate the variation within dyadic shells. Section~\ref{s:window}
treats the variation of annular partial sums and proves Theorems~\ref{t:general}
and \ref{t:main} and the $L^q$ part of Theorem~\ref{t:radial}.
We prove Theorem~\ref{t:sharp} and complete the proof of
Theorem~\ref{t:radial} in Section~\ref{s:sum}. Section~\ref{s:frost}
contains the proof of Theorem~\ref{t:frost} and examples of angular measures.
The paraproduct estimate used in Section~\ref{s:sum} is proved in
Appendix~\ref{s:appendix}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Our Fourier transform has phase $e^{-2\pi i x\cdot\xi}$.
We write $\check F$ for the inverse transform and $B(x,r)$ for a Euclidean ball.
\item We write $X\lesssim Y$ if $X\le CY$ for a positive constant independent
of the truncations, finite index sets and scale parameters, and $X\sim Y$
if also $Y\lesssim X$. Constants may depend on the dimension, the fixed
exponents and the chosen smooth cutoffs. Logarithms are natural unless a base
is indicated.
\item We denote the Hardy--Littlewood maximal function by $\M$ and use
$\M_u f=(\M(|f|^u))^{1/u}$ for $u>0$. For a normed space $E$,
$\|F\|_{L^p(E)}=\|\|F(\cdot)\|_E\|_p$, also for $0<p<1$.
We use $\rho_0=\min(1,p)$ when summing estimates in $L^p$.
\item We write $D=\|f\|_{p_1}\|g\|_{p_2}$.
The symbol $\mu_+$ denotes $\max(\mu,0)$. We use $1/\infty=0$.
\item The Fourier and shell indices are integers. In the proofs we take
$\|h\|_\infty\le1$ and recover the factor $\|h\|_\infty$ by homogeneity.
\end{itemize}
The inputs and the radial factor may be complex. For fixed $h$ an estimate
on real inputs extends to complex inputs by bilinearity, the triangle
inequality for variation and, in the weak case, a union of four superlevel
sets. For real radial factors, failure for $s^{i\tau}$ gives failure for
at least one of $\cos(\tau\log s)$ and $\sin(\tau\log s)$.

\section{Tests on the coordinate axes}\label{s:test}
\subsection{Gaussian partial sums}
We use the following consequence of the square variation estimates of
Qian \cite[Theorem~2.1]{Qian} and Lewko and Lewko \cite[Theorem~1]{LL}.
We give the elementary lower bound needed for the finite test.

\begin{lemma}\label{l:gauss}
For independent standard real Gaussians $G_1,\ldots,G_N$, let
$S_l=N^{-1/2}\sum_{j=1}^lG_j$, $0\le l\le N$. If $N=2^m$, then
$$
\mathbb P\{\V^2(S_l:0\le l\le N)>c\sqrt{\log m}\}\longrightarrow1
\quad(m\to\infty)
$$
for an absolute $c>0$.
\end{lemma}
\begin{proof}
Set $A=\sqrt{\log m}/4$. Select the maximal dyadic subintervals $I$ of
$\{1,\ldots,N\}$ for which $|\sum_{j\in I}G_j|\ge A\sqrt{|I|}$.
Fix a leaf of the dyadic tree. If the leaf is uncovered, it and all its
ancestors fail this inequality. By subtracting the sum on each child in
the chain from that on its parent, the absolute normalized sum on the
sibling is at most $(1+\sqrt2)A$. The $m$ sibling intervals are
deterministic disjoint sets for this fixed leaf. Thus the probability
that it is uncovered is bounded by
$$
\mathbb P(|G_1|\le3A)^m\le\exp\left(-c\,m e^{-9A^2/2}/(1+A)\right)=o(1).
$$
Here we integrated the Gaussian density on an interval of length
$(1+3A)^{-1}$ to the right of $3A$. By averaging over the leaves and
applying Markov's inequality, the selected intervals cover at least $N/2$
indices with probability tending to one. Both endpoints of each selected
increment can be retained in one increasing chain. On this event the
squared variation is therefore at least $A^2/2$.
\end{proof}

\subsection{A test with one locally constant input}\label{s:axistest}
Assume for now that the finite angular measure has mass zero and that
$F_i(\cdot,e)\in L^1(ds/s)$ for all $i,e$. We verify this integrability in
Sections~\ref{s:shell}, \ref{s:sum} and \ref{s:frost} for the classes used in
the theorems. The test requires only finite annular increments.
See also \cite{Tseng} for a Gaussian test for linear Hilbert truncations.

\begin{proposition}\label{l:obstruction}
Suppose that for a direction $e$ and a real $\tau$,
\begin{equation}\label{eq:mellin}
a=\int_0^\infty s^{i\tau}F_1(s,e)\,\frac{ds}{s}\ne0 .
\end{equation}
Then for $h(s)=s^{i\tau}$ the dyadic quadratic variation has no weak $L^p$
bound, even on smooth compactly supported inputs. Moreover, the weak
operator norm of the dyadic $r$-variation is at least $c|a|\sqrt{\log(1/(r-2))}$
as $r\downarrow2$. The same conclusions hold with $F_2$ in place of $F_1$.
\end{proposition}
\begin{proof}
Let $N=2^m$, choose an integer $K\ge1$ and define
\begin{equation}\label{eq:mod}
R_j=2^{2Kj}\quad(1\le j\le N),\quad
t_l=2^{-K(2l+1)}\quad(0\le l\le N).
\end{equation}

Choose $\chi\in C_c^\infty$ equal to one on $B(0,2)$. For independent circular complex Gaussians
$Z_j$ whose real and imaginary parts are independent standard normals, set
$$
f(x)=\chi(x)N^{-1/2}\sum_{j=1}^N Z_j R_j^{i\tau}e^{2\pi i R_j e\cdot x},
\quad g(x)=\chi(x).
$$

For each $x$, the random variable $f(x)$ has the same law as
$\chi(x)Z_1$. Tonelli's theorem and $p/p_1<1$ give
$$
\E\|f\|_{p_1}^{p}
\le \left(\E\|f\|_{p_1}^{p_1}\right)^{p/p_1}
=\left(\E|Z_1|^{p_1}\right)^{p/p_1}\|\chi\|_{p_1}^p .
$$
For $x\in B(0,1)$ both cutoffs are identically one on the region of integration
for $T^h_{t_l}-T^h_{t_0}$. In the $j$th summand, a change of variable in
\eqref{eq:inc} cancels the factor $R_j^{i\tau}$. The remaining factor
$e^{2\pi i R_j e\cdot x}$ rotates $Z_j$ independently of $l$.
Thus, for each fixed $x\in B(0,1)$, the vector of differences has the law of
$(Y_l)_{l=0}^N$, where
\begin{equation}\label{eq:model}
Y_l= N^{-1/2}\sum_{j=1}^N Z_j
\int_{R_jt_l}^{R_jt_0} s^{i\tau} F_1(s,e)\,\frac{ds}{s},
\quad 0\le l\le N.
\end{equation}

Reversing the order of the radii preserves variation. If the dyadic
weak operator norm is $C_r$, integration in $x$ and in the Gaussian
variables gives, for $u>0$ and $2\le r\le3$,
\begin{equation}\label{eq:weaktest}
|B(0,1)|\,\mathbb P\{\V^r(Y_l:0\le l\le N)>u\}
\le C_r^p u^{-p}\E\|f\|_{p_1}^p\|\chi\|_{p_2}^p .
\end{equation}
Keep $N$ fixed and let $K\to\infty$. We have $R_jt_0\ge2^K$, while
$R_jt_l=2^{K(2j-2l-1)}$ is at most $2^{-K}$ for $j\le l$ and at least
$2^K$ for $j>l$. Absolute integrability gives convergence of the coefficients
to $a\one_{\{j\le l\}}$. Realize all the vectors in \eqref{eq:model} for fixed
$N$ on one probability space using the same $Z_j$. By continuity of variation
on this finite set and Fatou for strict superlevel sets, \eqref{eq:weaktest}
holds for the limiting partial sums. After rotation and real projection
these sums have the law of $|a|S_l$ from Lemma~\ref{l:gauss}.

Every chain in this test has at most $N$ increments. Hence
$\V^r(S_l)\ge N^{1/r-1/2}\V^2(S_l)$. Taking $m\to\infty$ rules out a
finite $C_2$. For $r>2$ we use the choice of scale from \cite{ZK}. Set $\gamma_r=1/2-1/r$ and choose
$m=\lfloor1/\gamma_r\rfloor$. Then $N^{-\gamma_r}\ge1/2$ and
$\log m\sim\log(1/(r-2))$ as $r\downarrow2$. Apply \eqref{eq:weaktest}
at a sufficiently small fixed multiple of $|a|\sqrt{\log m}$ to obtain the lower
bound. Exchange the inputs and their angular blocks to test $F_2$.
\end{proof}

At $\tau=0$ this proposition tests the two total axis values.
If $\nu_i\ne0$, Fourier uniqueness for finite measures and $\nu_i(\R^n)=0$
give a ray on which $F_i$ is nonzero. By continuity, $v\mapsto F_i(e^v,e)$
is a nonzero integrable function. Fourier uniqueness on the line gives a
$\tau$ for which \eqref{eq:mellin} holds with index $i$.
This proves the necessity of \eqref{eq:zeroproj} whenever the estimate is
required for all bounded profiles.

\subsection{Two different cancellation conditions}\label{s:example}
Let $t=|\theta_1|^2$ and $v=t(1-t)$. Since the space of real polynomials
of degree at most two has dimension three, there is a nonzero polynomial
$P$ in this space such that
$$
\int_{\Sph}P(v)\dd\sigma=0,\quad
\int_{\Sph}P(v)\log t\dd\sigma=0.
$$
Set $\Omega=P(v)$. Interchanging the blocks gives the same identity
with $\log(1-t)$ in place of $\log t$. For this even kernel,
\begin{equation}\label{eq:cos}
m_i(e)=-\int_{\Sph}\Omega(\theta)\log|e\cdot\theta_i|\dd\sigma(\theta).
\end{equation}
Indeed, after multiplying the radial integrand by $e^{-\epsilon s}$,
we may subtract $\cos(2\pi s)$ by the mean-zero condition. For $|u|\le1$,
$$
\int_0^\infty e^{-\epsilon s}
\left(\cos(2\pi su)-\cos(2\pi s)\right)\,\frac{ds}{s}
=\frac12\log\frac{\epsilon^2+4\pi^2}{\epsilon^2+4\pi^2u^2}.
$$
The integrand is $O(s)$ at zero with respect to $ds$, uniformly in $u$.
The right-hand side lies between zero and $-\log|u|$ for $u\ne0$.
This majorant is integrable on the sphere for $u=e\cdot\theta_i$.
Dominated convergence and the radial integrability proved in
Section~\ref{s:axes} give \eqref{eq:cos}.

Conditionally on $t$, the unit direction of $\theta_1$ is uniform.
The conditional average of $\log|e\cdot\theta_1|$ is therefore
$\frac12\log t+c_n$. For $\theta_2$ it is $\frac12\log(1-t)+c_n$.
Both axis values vanish. On the other hand, testing $\nu_1$ against
$P(|y|^2(1-|y|^2))$ on the unit ball gives $\int_{\Sph}P(v)^2\dd\sigma>0$.
Thus \eqref{eq:zeroaxes} does not imply \eqref{eq:zeroproj}.

\section{Frequency separation and short variation}\label{s:shell}
\subsection{The shell multipliers}
Throughout this section assume $1<q\le\infty$ and \eqref{eq:range}.

For $k\in\Z$ let $b_k(s)=h(2^ks)$ on $[1,2)$. The increment
$A_k=T_{2^k}^h-T_{2^{k+1}}^h$ is given by
$$
A_k(f,g)(x)=\int_1^2 b_k(s)\int_{\Sph}\Omega(\theta)
f(x-2^k s\theta_1)g(x-2^k s\theta_2)\,d\sigma(\theta)\,\frac{ds}{s}.
$$
Conversely, any sequence of measurable $b_k$ with $|b_k|\le1$ defines such
an $h$ by dilation on each shell. The estimates below are uniform in these
profiles. We first work with Schwartz inputs.

Write $A_k^1 v=A_k(v,1)$, $A_k^2 v=A_k(1,v)$. These are finite-shell convolutions. Choose a radial
smooth cutoff $\phi$ equal to one on the unit ball and supported on the ball of radius two. Let
$P_j$ be the operator with symbol $\phi(2^{-j}\xi)$, $f_j=(P_j-P_{j-1})f$, and $g_j=(P_j-P_{j-1})g$.
The block $f_j$ has Fourier support in $2^{j-1}\le|\xi|\le2^{j+1}$.
Write $\mu=k+j$, so that $2^\mu$ is the product of the shell radius and
the frequency scale of $f_j$. We use $L=5$ for the separation of the two
frequencies and write $C_{f,g}=\|\Omega\|_qD$.

The normalized shell has Fourier transform
$$
M_k(\zeta)=\int_1^2 b_k(s)\widehat{\Omega\,d\sigma}(s\zeta)\,\frac{ds}{s}.
$$
The multiplier of $A_k$ is $M_k(2^k(\xi,\eta))$.
When $b\ge L$ we replace the low frequency factor $g_{j-b}(x-z)$ by
$g_{j-b}(x)$. The error decays both in $|\mu|$ and in $b$.

\begin{lemma}\label{l:sep}
There are $c,C>0$ such that for all integers $\mu,b$ and all the above profiles,
\begin{align}
\left\|\sum_j|A_{\mu-j}(f_j,g_{j-b})|\right\|_p
&\le C2^{-c|\mu|} C_{f,g} && (|b|< L),\label{e:comp}\\
\left\|\sum_j|A_{\mu-j}(f_j,g_{j-b})-
(A^1_{\mu-j}f_j)g_{j-b}|\right\|_p
&\le C2^{-c(|\mu|+b)}C_{f,g} && (b\ge L),\label{e:diff}\\
\left\|\left(\sum_j |A^1_{\mu-j}f_j|^2\right)^{1/2}\right\|_{p_1}
&\le C2^{-c|\mu|}\|\Omega\|_q\|f\|_{p_1} .\label{e:axis}
\end{align}
The estimates also hold with the inputs and axes interchanged.
\end{lemma}
\begin{proof}
It suffices to prove the inequalities for finite sums, with constants
independent of the sets of indices. We begin with $p_1=p_2=q=2$, so $p=1$.
For $R=2^\mu\ge1$ the normalized multiplier satisfies
\begin{equation}\label{e:fourier}
\max_{|\alpha|\le n+1}\sup_{|\zeta|\sim R}|\partial^\alpha M_k(\zeta)|
\lesssim R^{-1/4}\|\Omega\|_2,\quad \|M_k\|_2\lesssim\|\Omega\|_2 .
\end{equation}

The second estimate follows by Plancherel since the physical kernel is supported
in $1\le|u|<2$. For the first, write $\zeta=\lambda e$ with $|e|=1$ and set
$B(s)=\one_{[1,2)}(s)b_k(s)s^{|\alpha|-1}$. Differentiation under the integral
is justified by the bounded support and $\Omega\in L^1$. Thus
$$
\begin{aligned}
\partial^\alpha M_k(\lambda e)
&=(-2\pi i)^{|\alpha|}\int_{\Sph}\Omega(\theta)\theta^\alpha
\widehat B(\lambda e\cdot\theta)\dd\sigma(\theta),\\
|\partial^\alpha M_k(\lambda e)|^2
&\lesssim \|\Omega\|_2^2
\int_{-1}^1|\widehat B(\lambda v)|^2(1-v^2)^{(2n-3)/2}\dd v .
\end{aligned}
$$
For $n\ge2$ the last integral is bounded by $\lambda^{-1}\|B\|_2^2$.
For $n=1$ and $\lambda\ge2$, the contribution from $1-|v|<\lambda^{-1}$
is $O(\lambda^{-1/2}\|B\|_1^2)$. On the complement the weight is
at most $\lambda^{1/2}$, so Plancherel bounds this part by
$\lambda^{-1/2}\|B\|_2^2$. Both norms of $B$ are bounded independently
of the profile, and bounded frequencies follow directly from the first identity.

For $\mu\ge0$ choose a smooth annular cutoff $\psi$ such that
$\psi(2^k\zeta/R)=1$ on the Fourier supports of all pairs
$(f_j,g_{j-b})$ under consideration. One cutoff suffices since
$2^k|\xi|\sim R$ and $2^k|\eta|\lesssim R$ whenever $b\ge-L+1$.
For $m=M_k\psi(\cdot/R)$ the single-multiplier estimate of
Grafakos, He and Slav\'ikov\'a \cite[Corollary~5.2]{GHS} gives
$$
\|T_m\|_{L^2\times L^2\to L^1}
\lesssim \|m\|_2^{1/2}
\left(\max_{|\alpha|\le n+1}\|\partial^\alpha m\|_\infty\right)^{1/2}
\lesssim 2^{-\mu/8}\|\Omega\|_2 .
$$
Here $T_m$ denotes the bilinear Fourier multiplier with symbol $m$.
The product rule and $R\ge1$ give the last inequality from \eqref{e:fourier}.
Simultaneous dilation of both frequency variables preserves this operator norm.
Applying the estimate to the individual pairs and summing in $j$, we use
$$
\sum_j\|f_j\|_2\|g_{j-b}\|_2
\le\left(\sum_j\|f_j\|_2^2\right)^{1/2}
\left(\sum_j\|g_j\|_2^2\right)^{1/2}
\lesssim\|f\|_2\|g\|_2 .
$$

For the axis term, Plancherel and \eqref{e:fourier} give
$\|A_k^1 f_j\|_2\lesssim 2^{-\mu/4}\|\Omega\|_2\|f_j\|_2$.
This proves \eqref{e:axis} and bounds the absolute sum of the axis
products in \eqref{e:diff} by the same Cauchy--Schwarz estimate.

For $\mu<0$, subtract the unshifted product in the shell integral.
The estimate $\|f_j(\cdot-y)-f_j\|_2\lesssim2^j|y|\|f_j\|_2$
and its analogue for $g_{j-b}$ give the factor
$2^k(2^j+2^{j-b})\lesssim 2^\mu$ for $b\ge-L+1$.
For \eqref{e:axis} only the first difference occurs.
The error in \eqref{e:diff} contains the factor $g_{j-b}(x-z)-g_{j-b}(x)$
for every $\mu$, giving the further bound $C2^{\mu-b}$ after normalization.
Combining the two estimates with weights $31/32$ and $1/32$ yields
$$
\min\{2^{-|\mu|/8},2^{\mu-b}\}
\le 2^{-31|\mu|/256+(\mu-b)/32}
\le 2^{-(|\mu|+b)/32}.
$$

We next establish bounds without decay for other spatial exponents.
For bounded angular densities the absolute shell kernel is dominated by
$C\|\Omega\|_\infty$ times a product of normalized ball indicators of
radius $2^{k+1}$. Hence
$$
\sum_j |A_{\mu-j}(f_j,g_{j-b})|
\lesssim\|\Omega\|_\infty
\left(\sum_j|\M f_j|^2\right)^{1/2}
\left(\sum_j|\M g_{j-b}|^2\right)^{1/2}.
$$
The vector-valued maximal inequality \cite{FS}, Littlewood--Paley theory
and H\"older's inequality give the desired bound for all $1<p_1,p_2<\infty$.
For the axis product one replaces $\M g_{j-b}$ by $|g_{j-b}|$,
and for \eqref{e:axis} one uses the first square function alone.

For $L^1$ angular data take the norm inside the integral in $(s,\theta)$ for $p\ge1$, using the
common majorant $|\Omega(\theta)|\,ds\,d\sigma/s$. The translated first blocks are
$f_j(x-2^{-j}2^\mu s\theta_1)$ and the second blocks have shifts $2^{-(j-b)}2^{\mu-b}s\theta_2$.
Cauchy--Schwarz in $j$ and the shifted square function estimate \cite[Lemma~C]{Park} give a loss at
most $C(1+\mu_+)^2$, independent of $b$. Unshifted factors are allowed. The same proof gives the
one-factor bound for \eqref{e:axis} for all $p_1>1$.

We interpolate these bounds by applying the three-lines argument to the finite multilinear arrays before
taking their sequence norms. At the interior point choose a measurable
norming functional in the dual of the finite $\ell^1$ or $\ell^2$ target
at each $x$, setting it to zero at a zero output. Keep this functional
fixed on the strip. For simple inputs of finite support and unit norm
use the analytic powers of their absolute values with their phases retained.
If an input has interior exponent $a$ and edge exponents $a_0,a_1$,
the power is $a((1-z)/a_0+z/a_1)$ off its zero set, and the family is zero
on that set. For an input with both edge exponents infinite, keep the
input fixed. Apply the projection subtracting the angular mean after forming
the angular analytic family. It fixes the given density at the interior
point and has norm at most two on both edges.

The resulting scalar function $F(z,x)$ is a bounded analytic finite sum
for each $x$. The strip Poisson inequality for its logarithmic modulus and
Jensen's inequality on each edge give, with normalized harmonic probabilities
$\omega_i$ and edge output exponents $p^{(i)}$,
$$
|F(\theta,x)|\le
\prod_{d=0}^1
\left(\int |F(d+it,x)|^{p^{(d)}}\dd\omega_d(t)\right)^{w_d/p^{(d)}},
\quad (w_0,w_1)=(1-\theta,\theta).
$$
H\"older in space with $1/p=\sum w_i/p^{(i)}$ and Tonelli finish the argument even for $p<1$. Indeed
the two spatial H\"older exponents are $p^{(d)}/(pw_d)>1$, and their reciprocals sum to one.

Approximation by simple functions now gives the estimates for general data
on the finite arrays. For the bounded angular input we use uniform approximation.
The constants are independent of the array length.

To specify the interpolation points, write $x_i=1/p_i$.
For $\Omega\in L^\infty$ interpolate the estimate at $(1/2,1/2)$, using
$L^\infty\subset L^2$ on the sphere, with the bound at
$((x_i-\theta/2)/(1-\theta))_{i=1,2}$. For small $\theta>0$ the latter
point is in $(0,1)^2$. Giving the first estimate weight $\theta$ retains
exponential decay. For $1<q<\infty$ set $\gamma=1/q$. We choose
\begin{equation}\label{eq:convex}
x_i=\gamma u_i+(1-\gamma)v_i,\quad
0<u_i,v_i<1,\quad u_1+u_2<1 .
\end{equation}
Indeed we may choose $u_i$ sufficiently close to the lower endpoint of
$$
\max\{0,(x_i-1+\gamma)/\gamma\}<u_i<\min\{1,x_i/\gamma\}.
$$
When both lower endpoints are positive their sum is
$(x_1+x_2-2+2\gamma)/\gamma<1$ by \eqref{eq:range}.
Otherwise the sum is less than one since $x_i<1$. The estimate for
angular $L^1$ at $(u_1,u_2)$ and that for $L^\infty$ at $(v_1,v_2)$
give the result, since any fixed polynomial in $\mu_+$ is absorbed by
a smaller exponential decay. For \eqref{e:axis} the angular $L^1$
estimate already holds at every $p_1>1$, so the last interpolation uses
the same spatial exponent on both edges.
\end{proof}

\subsection{The multiplier on the axes}\label{s:axes}
The estimate \eqref{e:fourier} also gives the convergence needed in \eqref{eq:axes}.
In fact, for every unit vector $e$ in the joint space let
$F(s)=\widehat{\Omega\,d\sigma}(se)$. On a shell of index $k\ge0$, choose
$b_k(t)=\overline{F(2^kt)}/|F(2^kt)|$ where the denominator is nonzero and
set it to zero elsewhere. Thus $M_k(2^ke)$ equals the integral of $|F|$
on that shell with respect to $ds/s$. For bounded angular data
\eqref{e:fourier} gives decay $2^{-k/4}$. For finite $q>1$, split
$\Omega$ at height $2^{k/8}\|\Omega\|_q$. The part below the cutoff has
$L^2$ norm at most $C2^{k/8}\|\Omega\|_q$. The $L^1$ norm of the rest is
at most $2^{-k(q-1)/8}\|\Omega\|_q$. Neither high-frequency bound needs
mean zero. At $s<1$ cancellation gives $|F(s)|\lesssim s\|\Omega\|_1$.
Consequently $\int_0^\infty|F(s)|\,ds/s$ is uniformly bounded and its
tails tend to zero uniformly in $e$. The continuous function
$m(re)=\int_0^\infty F(s)\,ds/s$, $r>0$, represents the homogeneous
principal-value symbol. Indeed the finite annular symbols converge to it
off zero and are uniformly bounded, so Fourier inversion on Schwartz
inputs passes to the limit by dominated convergence. Its restrictions to
the two axes are $m_1,m_2$. This proves the integrability required by
Proposition~\ref{l:obstruction} for $L^q$ data.

\subsection{Radial subdivisions}\label{s:short}
\begin{proposition}\label{prop:short}
For arbitrary normalized profiles,
\begin{equation}\label{e:short}
\left\|\left(\sum_k(\V^2_{[2^k,2^{k+1}]}T^h)^2\right)^{1/2}\right\|_p
\lesssim C_{f,g}.
\end{equation}
\end{proposition}
\begin{proof}
For an integer $\ell\ge0$ divide $[1,2)$ into $N=2^\ell$ equal cells
$I_i$. Write $A_{k,i}$ for the shell with normalized profile
$b_k\one_{I_i}$. With $k=\mu-j$ we shall prove, for some $c'>0$,
\begin{equation}\label{e:cells}
\left\|\left(\sum_{j,i}|A_{k,i}(f_j,P_jg)|^2\right)^{1/2}\right\|_p
\lesssim 2^{-c'(|\mu|+\ell)} C_{f,g}.
\end{equation}
The same holds with $P_{j-1}$ in place of $P_j$ and with the roles exchanged.

We first obtain decay in $\mu$ independently of the subdivision.
Expanding $P_jg=\sum_{b\ge0}g_{j-b}$, we sum \eqref{e:comp}
over $0\le b<L$ and \eqref{e:diff} over $b\ge L$. For the remaining
terms we have
$$
\left(\sum_j |(A_k^1 f_j)P_{j-L}g|^2\right)^{1/2}
\lesssim \M g\,\left(\sum_j |A_k^1 f_j|^2\right)^{1/2}.
$$
Thus \eqref{e:axis} and summation in power $\rho_0$ give
$$
\left\|\left(\sum_j|A_{\mu-j}(f_j,P_jg)|^2\right)^{1/2}\right\|_p
\lesssim 2^{-c|\mu|}C_{f,g}.
$$
For $j$ in a finite set write $v_i(x)=(A_{\mu-j,i}(f_j,P_jg)(x))_j$.
The Hilbert space Khintchine inequality gives, for independent signs $\epsilon_i$,
$$
\left(\sum_i\|v_i(x)\|_{\ell^2}^2\right)^{p/2}
\lesssim_p \E_\epsilon\left\|\sum_i\epsilon_i v_i(x)\right\|_{\ell^2}^{p}.
$$
Since the $I_i$ are disjoint, the profile
$b_k\sum_i\epsilon_i\one_{I_i}$ has modulus at most one. Integrating the last
inequality and applying the preceding square function bound to each choice of
signs gives the desired decay in $\mu$, uniformly in $\ell$.

For bounded angular data take $1<u<\min(2,p_1,p_2)$. H\"older on a cell of relative volume
$O(N^{-1})$ gives
$$
|A_{k,i}(f_j,P_jg)|\lesssim\|\Omega\|_\infty N^{-1/u'}
\left(2^{-2nk}\int_{2^{-k}|(y,z)|\in I_i}
|f_j(x-y)P_jg(x-z)|^u\,dy\,dz\right)^{1/u}.
$$
Taking the $\ell^2$ norm in $i$, using $\|\cdot\|_{\ell^2}\le\|\cdot\|_{\ell^u}$
and then summing the integrals over disjoint cells, we obtain
$$
\left(\sum_i|A_{k,i}(f_j,P_jg)|^2\right)^{1/2}
\lesssim\|\Omega\|_\infty 2^{-\ell/u'}\M_u f_j\,\M_u(\M g).
$$
The maximal estimates apply since $p_1/u,p_2/u,2/u>1$.
The geometric mean of this estimate in $L^p(\ell_j^2)$ and the preceding
frequency estimate gives simultaneous exponential decay in $|\mu|$ and
$\ell$ for $\Omega\in L^\infty$.

For angular data in $L^1$ and $1/p_1+1/p_2\le1$, first bound the $\ell_i^2$
norm by the $\ell_i^1$ norm inside each $j$. The sum of the absolute
integrals is bounded by the positive integral over the whole shell.
Minkowski's inequality in $\ell_j^2$ and $L^p$ reduces the estimate to
a shifted square function of $f$ and a shifted low-pass maximal function
of $g$. Their shifts in units of $2^{-j}$ are $2^\mu s\theta_1$ and
$2^\mu s\theta_2$. By \cite[Lemma~C]{Park} the product of the two bounds
is at most $C(1+\mu_+)^2D$. Integration in $s$ and $\theta$ therefore
bounds the left side of \eqref{e:cells} by $C(1+\mu_+)^2\|\Omega\|_1D$.
Interpolating as in \eqref{eq:convex}
preserves a positive power of both decays and proves \eqref{e:cells}.
For $P_{j-1}g$ the expansion starts at $b=1$ and the second normalized shift
is halved. Interchanging the two angular blocks and the two inputs preserves
the estimates.

Let $D^\ell_{k,i}=A_{k,i}(f,g)$. Telescoping $P_jf\,P_jg$ at the two
translated points and grouping terms by $\mu=k+j$ gives
$$
D^\ell_{k,i}
=\sum_{\mu\in\Z}
\left[A_{k,i}(f_{\mu-k},P_{\mu-k}g)
+A_{k,i}(P_{\mu-k-1}f,g_{\mu-k})\right].
$$
For Schwartz inputs the identity follows by Fourier inversion and bounded
overlap of the annuli. By \eqref{e:cells},
$$
\|(D_{k,i}^{\ell})\|_{L^p(\ell^2)}^{\rho_0}
\lesssim C_{f,g}^{\rho_0}
\sum_{\mu\in\Z}2^{-c'\rho_0(|\mu|+\ell)} .
$$

After rescaling a shell to $[1,2]$, each interval in a partition is
the union, up to endpoints, of its maximal dyadic subintervals. At any
level there are at most two of these, one at either boundary. Distinct
partition intervals use disjoint cells. Applying Minkowski's inequality
in the sequence of increments and Cauchy--Schwarz to the cells
at each level gives the pointwise inequality
\begin{equation}\label{eq:chainshort}
\left(\sum_k(\V^2_{[2^k,2^{k+1}]} T^h(f,g))^2\right)^{1/2}
\le\sqrt2\sum_{\ell\ge0}\left(\sum_{k,i}|D^\ell_{k,i}|^2\right)^{1/2}.
\end{equation}
Indeed the right-hand side bounds every choice of partitions on a finite
family of shells. Countable additivity follows from absolute integrability on
each shell. We may therefore take the supremum over the partitions and
increase the family. Taking the $L^p$ quasi-norm to power $\rho_0$ now
leaves a convergent geometric series in $\ell$.
\end{proof}

\section{Long variation and the sharp range of exponents}\label{s:window}
\subsection{Two estimates for annular partial sums}
For a path $a$ on $\Z$, consider finite lists of pairs
$u_1<v_1\le\cdots\le u_m<v_m$ of integers. Define
$$
\begin{aligned}
U_N(a)&=\sup_{m\le N}
\left(\sum_{i=1}^m |a_{v_i}-a_{u_i}|^2\right)^{1/2},\\
R_N(a)&=\sup_{v_i-u_i\le N\ \text{for all }i}
\left(\sum_{i=1}^m |a_{v_i}-a_{u_i}|^2\right)^{1/2}.
\end{aligned}
$$
Each supremum ranges over the indicated lists, with zero for the empty list.
The first limits the number of increments. The second allows any number but
limits the length of each increment. We shall use the first to control $\V^r$
and the second to handle cancellation on the axes.

\begin{lemma}\label{l:window}
Let $0<v<\infty$, $0<c<C$ and let $(h_j)$ be a finite sequence of Schwartz
functions with $\op{supp}\widehat h_j\subset\{\xi:c2^j\le|\xi|\le C2^j\}$.
Write $S_t=\sum_{j\le t}h_j$ for $t\in\Z$ and
$G=(\sum_j|h_j|^2)^{1/2}$. For $N\ge1$ an integer,
\begin{equation}\label{eq:window}
\|U_N(S)\|_v+\|R_N(S)\|_v+
\|\V^2_t(S_{t+N}-S_t)\|_v
\lesssim_{v,c,C,n}\Lambda(N)\|G\|_v .
\end{equation}
For $2<r<\infty$,
\begin{equation}\label{eq:annular}
\|\V^r_t(S_t)\|_v\lesssim_{v,c,C,n} \mathcal L(r)\|G\|_v .
\end{equation}
\end{lemma}

L\'epingle's inequality \cite[Proposition~2(a)]{Lep} gives martingale variation
bounds of order $r>2$. We prove the two estimates above from a bound on the
quadratic variation of a finite number of increments. The dependence on
$N$ in \eqref{eq:window} determines both the factor $\mathcal L(r)$
in \eqref{eq:annular} and the angular integrability in Theorem~\ref{t:sharp}.

\subsection{From martingales to annular sums}
\begin{proof}[Proof of Lemma~\ref{l:window}]
For a continuous path $X$ on $[0,s]$, define
$$
U_M(X;s)=\max_{0\le a_1\le b_1\le\cdots\le a_M\le b_M\le s}
\left(\sum_{j=1}^M|X(b_j)-X(a_j)|^2\right)^{1/2}.
$$

For related Gaussian path estimates in terms of $\psi$-variation see
Friz and Oberhauser \cite[Theorem~15]{FO}. We begin with the estimate
\begin{equation}\label{eq:bm}
\E U_M(B;1)^2\lesssim\log\log(e^e+M)
\end{equation}
for a standard real Brownian motion $B$. For $M=1$ it follows from the
reflection principle. For $M\ge2$ choose $J=\lceil2\log_2 M\rceil$.
For $t\in[0,1]$ let $Z_l(t)$ be the oscillation of $B$ on the intersection
of $[0,1]$ with $[t-2^{-l},t+2^{-l}]$, multiplied by $2^{l/2}$. For fixed $t$
the reflection principle and a union bound give
$$
\mathbb P\left\{\max_{0\le l\le J}Z_l(t)>u\right\}
\le\min\{1,C(J+1)e^{-cu^2}\}.
$$
For any interval $I$ containing $t$ with $2^{-l-1}<|I|\le 2^{-l}$,
the squared increment $|\Delta_I B|^2$ is at most $2|I|Z_l(t)^2$.
Consequently every disjoint list of intervals satisfies
$$
\sum_{|I|\ge 2^{-J}}|\Delta_I B|^2
\le 2\int_0^1\max_{0\le l\le J}Z_l(t)^2\dd t .
$$
The bound holds simultaneously for all lists, and its expectation is
$O(\log(2+J))$ by integration of the tail estimate.
Every remaining interval lies in two adjacent cells of length $2^{-J}$.
The expected maximum squared oscillation on the doubled cells is
$O((J+1)2^{-J})$ by the same tail estimate with $2^J$ cells.
The contribution of at most $M$ such intervals is therefore bounded in
expectation by $CM(J+1)2^{-J}\lesssim1$. This proves \eqref{eq:bm}.

Let $T$ be a stopping time with $\E T<\infty$ and set $U_s=U_M(B;s)$.
Path continuity and compactness of the endpoint simplex give continuity
of $U_s$, and approximation by rational endpoints gives adaptedness.
For $\lambda>0$ and $b>0$ define
$$
\tau=\inf\{s:U_s\ge\lambda\},\quad d_\lambda=b\lambda^2/\Lambda(M)^2 .
$$
Splitting the one interval that can cross $\tau$ leaves at most $M$
increments on either side. By Minkowski's inequality, on
$\{U_T>2\lambda,\ T\le d_\lambda\}$ the variation after $\tau$ exceeds
$\lambda$. Since $\{\tau\le T\}$ is measurable at $\tau$, the strong
Markov property, Brownian scaling and \eqref{eq:bm} give
$$
\begin{aligned}
\mathbb P(U_T>2\lambda)
&\le \mathbb P(T>d_\lambda)+
\mathbb P(\tau\le T)\mathbb P(U_M(B;d_\lambda)>\lambda)\\
&\le \mathbb P(T>d_\lambda)+Cb\,\mathbb P(U_T\ge\lambda).
\end{aligned}
$$
The bound $U_T\le2\sqrt M\sup_{s\le T}|B_s|$ and Doob's inequality
applied up to $T\wedge j$ imply $\E U_T^2<\infty$ upon letting $j\to\infty$.
Integration against $2\lambda\dd\lambda$ thus gives
$$
(1/4-Cb)\E U_T^2\le b^{-1}\Lambda(M)^2\E T.
$$
Choosing $b$ so that $Cb\le1/8$ yields
\begin{equation}\label{eq:random}
\E U_M(B;T)^2\lesssim\Lambda(M)^2\E T .
\end{equation}

A real binary martingale on a finite tree with equiprobable children, starting at zero, is embedded
successively by stopping Brownian motion at displacements $\pm a$ for its next conditional increment
$\pm a$. Exit signs have equal probability and the conditional mean duration is $a^2$, by the
Brownian square martingale. For $a>0$ this follows first at the exit time capped by an integer $l$,
where the stopped displacement is bounded by $a$, and then by monotone convergence for the duration
and bounded convergence for the square. In particular the exit time is finite almost surely. For
$a=0$ use an independent coin for the child and no elapsed time. The coins may be supplied
independently at the start. Thus $\E T$ is exactly the terminal second moment by orthogonality. A
dyadic martingale on cubes in $\R^n$ refines to a binary one by revealing the $n$ coordinates one at
a time.

Let $0=\tau_0\le\cdots\le\tau_J=T$ be the embedding times of the
original generations of a real martingale, using the Brownian filtration
initially enlarged by the independent coins. Pathwise, every admissible
list of at most $M$ increments of the sampled path gives such a list
for the continuous path on $[0,T]$. Repeated times contribute zero. Thus
$$
U_M((B_{\tau_j})_{j=0}^J)\le U_M(B;T).
$$

Only the embedding times for the fixed generations need be stopping times.
The maximizing list can depend on the entire sample path.
Let $E_t$ be conditional expectation on dyadic cubes of side $2^{-t}$.
On a finite interval of generations $[u,v]$, subtract $E_u H$ and
apply \eqref{eq:random} to each real component on each cube of generation
$u$, with normalized measure. Summing over these cubes gives
$$
\|U_M((E_tH)_{u\le t\le v})\|_2^2
\lesssim \Lambda(M)^2\|E_v H-E_u H\|_2^2.
$$
For $I_j=[jN,(j+1)N]$ each partition has at most $N$ increments, and any
interval of length at most $N$ splits into at most two block intervals.
It follows that
$$
\begin{aligned}
\|R_N((E_tH)_t)\|_2^2
&\le 2\sum_j\|\V^2_{I_j}(E_tH)\|_2^2\\
&\lesssim\Lambda(N)^2\sum_j\|E_{(j+1)N}H-E_{jN}H\|_2^2
\le\Lambda(N)^2 C\|H\|_2^2
\end{aligned}
$$
by orthogonality. Exhausting $\Z$ in the estimate for $U_M$ gives the
same bound for $U_N$.

To pass from $E_t$ to the smooth projections $P_t$ of Section~\ref{s:shell},
write $D_k=E_k-E_{k-1}$. We have
$$
\|(P_t-E_t)D_kH\|_2\lesssim \|D_kH\|_2
\begin{cases}
2^{t-k},&k>t,\\
2^{(k-t)/2},&k\le t.
\end{cases}
$$
For $k>t$, $E_tD_k=0$. Pair $P_tD_kH$ with $u\in L^2$ and use the
cancellation of $D_kH$ on each cube of side $2^{-k+1}$. By the Poincar\'e
inequality on these cubes,
$$
\|P_t^*u-E_{k-1}P_t^*u\|_2
\lesssim 2^{-k}\|\nabla P_t^*u\|_2\lesssim 2^{t-k}\|u\|_2 .
$$
For $k\le t$, $E_tD_kH=D_kH$ is constant on cubes of side $2^{-k}$. A
translation by $y$ changes its value only in boundary strips when
$|y|<2^{-k}$. In each cube the strips have relative measure at most
$C2^k|y|$. Applying this observation to both translates gives
$$
\|D_kH(\cdot-y)-D_kH\|_2
\lesssim\min(1,2^k|y|)^{1/2}\|D_kH\|_2 .
$$
Integration against $2^{nt}|\check\phi(2^ty)|$ proves the second bound.
Young's inequality on $\Z$ and orthogonality now give
$$
\sum_t\|(P_t-E_t)H\|_2^2\lesssim\sum_k\|D_kH\|_2^2=\|H\|_2^2 .
$$
Since an index can occur at most twice as an endpoint,
$U_N(b),R_N(b)\le 2\|b\|_{\ell^2}$. Hence both $L^2$ estimates for
$(E_tH)_t$ hold for $(P_tH)_t$.

Let $\mathcal B$ be the quotient of the space of paths on a finite
interval of integers by the constant paths, equipped with either
$U_N/\Lambda(N)$ or $R_N/\Lambda(N)$. Since both seminorms before
normalization are bounded by $\V^1$, the convolution kernel
$\mathcal K(x)=(2^{tn}\check\phi(2^t x))_t$ satisfies, for $x\ne0$,
$$
\|\partial^\alpha\mathcal K(x)\|_{\mathcal B}
\lesssim_\alpha\sum_{t\in\Z}2^{t(n+|\alpha|)}
(1+2^t|x|)^{-n-|\alpha|-1}
\lesssim_\alpha |x|^{-n-|\alpha|}.
$$
Together with the $L^2$ estimate this gives uniform $L^v$ bounds for
$1<v<\infty$. In fact for the operator and its adjoint the good part of a
Calder\'on--Zygmund decomposition uses the $L^2$ bound. Subtracting the
kernel at the center of each bad cube and integrating the first derivative
bound off the enlarged cube gives weak type $(1,1)$. Interpolation and
duality give the stated range with constants independent of the dimension
of the path space.

Let $0<v\le1$ and $s=\lfloor n(1/v-1)\rfloor$. A $(v,2,s)$-atom
$a$ supported on $B=B(z,\rho)$ satisfies $\|a\|_2\le |B|^{1/2-1/v}$
and $\int x^\alpha a(x)\dd x=0$ for $|\alpha|\le s$. On $2B$ the
integral of the $v$th power of the output is at most
$C|B|^{1-v/2}\|a\|_2^v\lesssim1$.

Off $2B$ the moments through order $s$ and the kernel derivative of order
$s+1$ give
$$
\|(P_t a(x))_t\|_{\mathcal B}\lesssim
|B|^{1-1/v}\rho^{s+1}|x-z|^{-n-s-1}.
$$
Its $v$th power has uniformly bounded integral there since $v(n+s+1)>n$.
Atomic decomposition and the $v$th power triangle inequality now give the
bound from the real Hardy space $H^v$ to $L^v(\mathcal B)$. Convergence of
the expansion in $\Sch'$ implies pointwise convergence after convolution
with each of the finitely many Schwartz kernels, so Fatou applies.

We now apply this estimate to $H=\sum_j h_j$ and use $H^v=L^v$ for $v>1$. We need
\begin{equation}\label{eq:synth}
\|H\|_{H^v}+
\left\|\left(\sum_t|S_t-P_tH|^2\right)^{1/2}\right\|_v
\lesssim_{v,c,C,n}\|G\|_v .
\end{equation}
Choose $0<a<\min(1,v)$ and $A>n/a$. The band-limited Peetre estimate \cite{Peetre}, in the form of
\cite[(2.2)]{Park}, gives
$$
h_j^*(x)=\sup_y\frac{|h_j(x-y)|}{(1+2^j|y|)^A}
\lesssim[\M(|h_j|^a)(x)]^{1/a}.
$$
To see the uniformity, reproduce $h_j$ by a Schwartz cutoff at scale $2^{-j}$.
In that integral bound $|h_j(x-z)|^{1-a}$ by
$h_j^*(x)^{1-a}(1+2^j|z|)^{A(1-a)}$. Use
$1+2^j|z|\le(1+2^j|y|)(1+2^j|z-y|)$
to bound the quotient defining $h_j^*$ by
$$
C h_j^*(x)^{1-a}
\int 2^{jn}(1+2^j|z|)^{-Aa}|h_j(x-z)|^a\dd z .
$$
Taking the supremum and dividing proves the bound when $h_j^*(x)>0$.
The vector maximal theorem \cite{FS} applies at $v/a,2/a>1$.
For an annular resolution of the identity, the block at scale $2^l$
in $H$ involves only $|l-j|\le C_0$, each convolution bounded by
$Ch_j^*$. The Littlewood--Paley characterization of $H^v$ \cite[Section~2.2]{Gra}
gives the first term in \eqref{eq:synth}. The finite sum $H$ has Fourier
support away from zero and hence no polynomial ambiguity.
For the second term $P_t h_j=h_j$ if $C2^j\le 2^t$, and $P_t h_j=0$
if $c2^j\ge2^{t+1}$. Increasing $C_0$ if necessary, only $|t-j|\le C_0$
contribute to $S_t-P_t H$, with the same pointwise majorant.
This proves \eqref{eq:synth}. Both $U_N$ and $R_N$ are bounded by
twice the $\ell^2$ norm on the error sequence. Apply the smooth bounds to
$H$ and then exhaust the index set to obtain the first two estimates
of \eqref{eq:window}.

For the last estimate, an increment of $S_{t+N}-S_t$ from $u$ to $w$
is the sum over the second interval below minus the sum over the first,
$$
(u,\min(w,u+N)]\quad\text{and}\quad(\max(w,u+N),w+N].
$$
For an increasing chain each of the two lists consists of disjoint intervals
of length at most $N$, giving $2R_N(S)$ as an upper bound.

To deduce \eqref{eq:annular}, we group the increments by rank.
Set $\gamma_r=1/2-1/r$ and $K=\lceil2^{1/\gamma_r}\rceil$. Rearrange the
absolute increments of a finite chain in decreasing order $d_i^*$, appending zeros.
Any subset of these increments may be taken in its original order in $U_M$.
The first $K$ terms have $\ell^r$ norm at most $U_K$. On the block
$K^l<i\le K^{l+1}$, $l\ge1$, the maximum is at most
$K^{-l/2}U_{K^{l+1}}$ and the square sum is at most $U_{K^{l+1}}^2$.
Consequently
$$
\left(\sum_{K^l<i\le K^{l+1}}(d_i^*)^r\right)^{1/r}
\le K^{-l\gamma_r}U_{K^{l+1}}\le 2^{-l}U_{K^{l+1}}.
$$
The bound is independent of the chosen chain. Taking the supremum gives
$$
\V^r(S)\le \sum_{l\ge0}2^{-l}U_{K^{l+1}}(S).
$$
Let $\rho_v=\min(1,v)$. Using \eqref{eq:window},
$$
\|\V^r(S)\|_v^{\rho_v}\lesssim
\|G\|_v^{\rho_v}
\sum_{l\ge0}2^{-l\rho_v}\Lambda(K^{l+1})^{\rho_v}.
$$
The constant is independent of $r$. Since $\log K\le C/\gamma_r$,
$$
\Lambda(K^{l+1})^2\lesssim\log(e+\gamma_r^{-1})+\log(l+1),
\quad \gamma_r^{-1}=2+4/(r-2).
$$
Summing the geometric weights proves \eqref{eq:annular}.
\end{proof}

\subsection{The dyadic truncations}\label{s:power}
Until Section~\ref{s:sharpq} assume \eqref{eq:range} with $1<q\le\infty$.
Following the long and short variation decomposition in \cite{JSW}, we use
the inequality
\begin{equation}\label{eq:split}
\V^r(G)\le \V^r(G(2^t):t\in\Z)+
2\left(\sum_k(\V^2_{[2^k,2^{k+1}]}G)^2\right)^{1/2}
\end{equation}
for every path $G$ and $2\le r<\infty$.
Indeed, split each interval of a partition at the first and last dyadic
radii it contains. The middle pieces have disjoint interiors and dyadic
endpoints. The left and right pieces form two lists, each controlled in
$\ell^2$ by the short square function. An interval containing no dyadic
radius is assigned entirely to the left list. The inequality follows from
the triangle inequality in $\ell^r$ and $\|\cdot\|_{\ell^r}\le\|\cdot\|_{\ell^2}$.

For the dyadic increments, decompose the two input frequencies into
comparable blocks and two separated regions as in Lemma~\ref{l:sep}.
Write $H^1_{\mu,j}=(A^1_{\mu-j}f_j)P_{j-L}g$ and
$H^2_{\mu,j}=(A^2_{\mu-j}g_j)P_{j-L}f$. The result is
\begin{equation}\label{eq:shellsplit}
A_k(f,g)=E_k+\sum_{\mu\in\Z}\sum_{i=1}^2 H^i_{\mu,\mu-k},
\end{equation}
where
\begin{equation}\label{eq:shellsums}
\left\|\sum_k |E_k|\right\|_p\lesssim C_{f,g},\quad
\left\|\left(\sum_j |H^i_{\mu,j}|^2\right)^{1/2}\right\|_p
\lesssim 2^{-c|\mu|}C_{f,g}.
\end{equation}
Here $E_k$ contains each comparable pair in \eqref{e:comp} once.
For gaps $b\ge L$ it includes the differences in \eqref{e:diff} in both orientations. The bounds
follow by summing
in power $\rho_0=\min(1,p)$, using \eqref{e:axis} and
$\sup_j |P_{j-L}g|\lesssim\M g$ for the first axis, and its analogue
for the second. The block expansions on each fixed shell follow by
Fourier inversion, since the transforms of the Schwartz inputs are
integrable and the blocks have bounded overlap. The first bound in
\eqref{eq:shellsums} gives absolute convergence of the remainders
almost everywhere. The second gives absolute summability in $\mu$ for
each fixed $k$ by the $\rho_0$ power inequality.

The Fourier support of each $H^i_{\mu,j}$ lies in
$\{2^{j-2}\le|\xi|\le2^{j+2}\}$. In fact the high block has frequencies
between $2^{j-1}$ and $2^{j+1}$, the axis convolution preserves that
support, and the low factor has frequencies at most $2^{j-L+1}$.
\begin{proof}[Proof of the upper bound in Theorem~\ref{t:general}]
First take Schwartz data. For a finite interval $F\subset\Z$ of shell indices
use the tails $\sum_{k\in F,\,k\ge t}A_k(f,g)$. The remainders in
\eqref{eq:shellsplit} contribute at most $\sum_k|E_k|$ pointwise to any
variation of order at least one. For each axis and fixed $\mu$ the remaining tail is
$$
\sum_{j\le\mu-t}\one_{\{\mu-j\in F\}}H^i_{\mu,j}.
$$
Apply \eqref{eq:annular} with $v=p$, reversing the integer order. Its variation
has $L^p$ quasi-norm at most $C \mathcal L(r)2^{-c|\mu|} C_{f,g}$, uniformly in $F$.
By the pointwise triangle inequality for variation and the spatial $\rho_0$ power
inequality the sum over $\mu$ is bounded by
$$
C \mathcal L(r) C_{f,g}\left(\sum_\mu 2^{-\rho_0 c|\mu|}\right)^{1/\rho_0}.
$$
Each finite family of dyadic differences stabilizes as $F=[-J,J]\cap\Z$
increases to $\Z$. Fatou, first for all chains on a finite threshold
set and then by exhaustion, proves the long estimate. Equations
\eqref{eq:split} and \eqref{e:short} prove \eqref{eq:full}.
The extension to all inputs is given in Section~\ref{s:extension}.
By Proposition~\ref{l:obstruction} with $\tau=0$, the order of $\mathcal L(r)$
is necessary even with a weak target whenever a fixed homogeneous kernel
has a nonzero axis value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main} and the $L^q$ part of Theorem~\ref{t:radial}]
The integrability proved in Section~\ref{s:axes} justifies the tests in
Section~\ref{s:axistest}. If \eqref{eq:zeroproj} holds, each $A_k^i$ vanishes
for every profile by its definition. Thus only the absolutely summable
remainder in \eqref{eq:shellsplit} contributes at dyadic radii.

Now let $h=1$ and assume \eqref{eq:zeroaxes}. For each fixed $j$ we have
$\sum_\mu H^i_{\mu,j}=0$. For instance, the multiplier of $\sum_k A_k^1$
at $\xi\ne0$ equals $m_1(\xi/|\xi|)$ by a radial change of variable.
After the substitution $s\mapsto s|\xi|$, the tail bounds of
Section~\ref{s:axes} give absolute convergence uniformly for $\xi$ in each
fixed input annulus. This justifies Fourier inversion.

Since the sum in $\mu$ is zero for each $j$, we can subtract from the
coefficient of $H^i_{\mu,j}$ a cutoff independent of $\mu$. Define
\begin{equation}\label{eq:compensate}
C^i_{\mu,t}=\sum_j
(\one_{\{j\le\mu-t\}}-\one_{\{j\le-t\}})H^i_{\mu,j}.
\end{equation}
For fixed $\mu$ this is a signed sum over $|\mu|$ consecutive indices.
Translation in the sequence variable preserves $\ell^2$, whence
$$
\left(\sum_t|C^i_{\mu,t}|^2\right)^{1/2}
\le |\mu|\left(\sum_j |H^i_{\mu,j}|^2\right)^{1/2}.
$$
By \eqref{eq:shellsums} the sum $C_t^i=\sum_\mu C^i_{\mu,t}$ belongs
to $L^p(\ell_t^2)$ with norm at most $C C_{f,g}$, since
$\sum_\mu(|\mu|2^{-c|\mu|})^{\rho_0}<\infty$.

To verify that the compensated sums give the required dyadic differences,
observe that for integers $s<t$,
$$
C^i_{\mu,s}-C^i_{\mu,t}=
\sum_{s\le\mu-j<t} H^i_{\mu,j}-\sum_{s\le-j<t}H^i_{\mu,j}.
$$
Each sum contains $t-s$ terms. By Cauchy--Schwarz and
\eqref{eq:shellsums}, the $L^p$ quasi-norm of the sum of the absolute
values in either interval is at most $C\sqrt{t-s}\,2^{-c|\mu|}C_{f,g}$.
After summation in $\mu$ the second term vanishes. Hence
$$
T_{2^s}(f,g)-T_{2^t}(f,g)=
\sum_{s\le k<t}E_k+\sum_{i=1}^2(C_s^i-C_t^i).
$$
Since $\V^2(C_t^i:t\in\Z)\le2\|(C_t^i)\|_{\ell^2}$, the long estimate
follows. Use \eqref{eq:split} and \eqref{e:short} for the full estimate
and Section~\ref{s:extension} for the extension.
\end{proof}

\subsection{Spatial inputs and principal values}\label{s:extension}
We first bound the integral of the absolute value on a fixed annulus.
For $p\ge1$ Minkowski and H\"older give the required single-shell bound
with angular $L^1$ norm. We give a direct estimate for $1/2<p<1$ at
$q_c=(2-1/p)^{-1}$. Let $S_R$ be the positive integral on $R<|u|<2R$
with angular density $|\Omega|$ and $h=1$, applied to $|f|,|g|$.
Tile space by cubes $Q$ of side $R$ and write $f_Q=|f|\one_{5Q}$
and $g_Q=|g|\one_{5Q}$. These restrictions leave $S_R$ unchanged on $Q$.
Let $\widetilde f_Q(x)=f_Q(-x)$. By Tonelli and H\"older in $(y,z)$,
$$
\begin{aligned}
\int_Q S_R
&\le \int_{R<|(y,z)|<2R}
\frac{|\Omega(u/|u|)|}{|u|^{2n}}
(\widetilde f_Q*g_Q)(y-z)\dd y\dd z\\
&\lesssim R^{-2n/q_c'}\|\Omega\|_{q_c}
R^{n/q_c'}\|\widetilde f_Q*g_Q\|_{q_c'}\\
&\lesssim R^{-n/q_c'}\|\Omega\|_{q_c}\|f_Q\|_{p_1}\|g_Q\|_{p_2}.
\end{aligned}
$$
The free variable at fixed $y-z$ ranges over volume $O(R^n)$, and
$1+1/q_c'=1/p$ gives the last line by Young's inequality.
The factor $|Q|^{1/p-1}$ in $\|S_R\|_{L^p(Q)}\le |Q|^{1/p-1}\int_Q S_R$
cancels the power of $R$. Sum the $p$th powers using sequence H\"older
and bounded overlap of $5Q$. Thus a single shell is bounded even at equality.

For $q$ as in \eqref{eq:range}, choose $1<q_0<q$ with $1/p+1/q_0<2$.
The preceding estimates give the positive bound with angular norm
$\|\Omega\|_{q_0}$ on every dyadic shell. Fix $0<\gamma<n/p$.
On the shell $R=2^k$, $k\ge0$, the part where $|\Omega|\le 2^{\gamma k}$
contributes pointwise at most $C2^{-k(n/p-\gamma)}D$ by H\"older on
the two balls of radius $2^{k+1}$. For finite $q$ the remaining angular
part has $L^{q_0}$ norm at most
$2^{-\gamma k(q/q_0-1)}\|\Omega\|_q^{q/q_0}$. For $q=\infty$ it
eventually vanishes. Summation in power $\rho_0$ and monotone convergence
prove absolute convergence for all positive radii on one set of full measure.
The paths there are locally absolutely continuous and vanish at infinity.

Approximate both inputs by Schwartz functions. The positive finite-annulus
bound and bilinearity give convergence in $L^p$ of every fixed increment.
One subsequence converges almost everywhere on all rational endpoint pairs.
Continuity permits approximation of any finite ordered chain by rational
chains. Fatou thus gives the estimates for the original inputs.
Finite variation rules out infinitely many disjoint increments above
a fixed positive size. Hence the limit at zero exists almost everywhere.
The variation dominates the absolute value at every radius since the path
vanishes at infinity. Dominated convergence applied to $p$th powers gives
convergence also in $L^p$.

\subsection{The angular boundary and its Lorentz refinement}\label{s:sharpq}
\begin{proof}[Proof of the necessity in Theorem~\ref{t:general}]
It suffices to take $h=1$. For $1/2<p<1$ let $1/q_c=2-1/p$.

Write $\Delta_\pm=|\theta_1\pm\theta_2|$. For small $u>0$,
$\sigma\{\Delta_-<u\}\sim u^n$. In fact, in the orthogonal coordinates
$w=(\theta_1-\theta_2)/\sqrt2$ and
$(\theta_1+\theta_2)/\sqrt2=(1-|w|^2)^{1/2}\xi$
the area element is $(1-|w|^2)^{(n-2)/2}\dd w\dd\sigma_{n-1}(\xi)$.
The formula follows from the tangential scale $(1-|w|^2)^{1/2}$
and the graph factor $(1-|w|^2)^{-1/2}$. For $n=1$ the two signs
of $\xi$ give the two branches. Reflection gives the same measure for $\Delta_+$.

Take $s>p$ and choose $1/s<\beta\le1/p$. For small $\eta>0$ set
$$
a(u)=u^{-n/q_c}[\log(e/u)]^{-\beta}\quad(0<u<\eta)
$$
and set $a=0$ elsewhere. Take $\eta$ small enough for $a$ to be decreasing
on $(0,\eta)$. Write
$$
\Omega(\theta)=a(\Delta_-)-a(\Delta_+).
$$
It is odd under reflection of either block, so both pushforwards vanish.
The tube formula gives $\Omega^*(t)\sim t^{-1/q_c}[\log(e/t)]^{-\beta}$
near zero. Hence $\Omega\in L^{q_c,s}$ by $\beta s>1$ for finite $s$,
with the supremum bound immediate for $s=\infty$.

Choose nonnegative smooth inputs of mass one supported in $B(e_1,1/8)$
and $B(-e_1,1/8)$. For input locations $y_1,y_2$ in these balls let
$L_x=|(x-y_1,x-y_2)|$. For $|x|$ large, $L_x\sim |x|$,
$\Delta_-=|y_1-y_2|/L_x\sim |x|^{-1}$, and
$\Delta_+=|2x-y_1-y_2|/L_x$ tends uniformly to $\sqrt2$.
Thus on this region
$$
\V^r(T(f,g))(x)\ge |T_1(f,g)(x)|
\gtrsim |x|^{-n/p}(\log|x|)^{-\beta}.
$$
The first inequality follows by taking the second radius beyond both supports
for this $x$. The $p$th power is not integrable because
$\int^\infty R^{-1}(\log R)^{-p\beta}\dd R=\infty$.
Replacing $a$ by $\min(a,M)$ in both terms keeps both projections zero
and the angular quasi-norm bounded. Monotone convergence on the tested
region gives a contradiction to a uniform estimate for these bounded kernels.
With $s=q_c$ the example belongs to $L^{q_c}$, hence also to every
$L^q$ with $1<q\le q_c$. This covers all failures of \eqref{eq:range}.
\end{proof}

The test refines the diagonal obstruction of Dosidis and Slav\'ikov\'a
\cite{DS}. In particular, it does not settle sufficiency of $L^{q_c,p}$
or weak boundedness for angular $L^{q_c}$ at equality.

\section{Sharp angular conditions in the Banach range}\label{s:sum}
We assume $p\ge1$ in this section, except for the example at the end.
If the individual estimates for $H^i_{\mu,j}$ have no decay for
$1\le\mu\le N$, the bound for \eqref{eq:compensate} by the square function
of its values introduces a factor $|\mu|$. Summing this bound in $\mu$
would give a factor of order $N^2$. Instead, \eqref{eq:window} gives
$\Lambda(|\mu|)$ for each window. To obtain the desired angular condition
we must also estimate the remaining terms in the band without a further
logarithmic loss.

\subsection{Estimates for one frequency band}\label{s:band}
For a mean-zero angular function $\omega$ write $B_k$ for $A_k$ with
$\Omega$ replaced by $\omega$, and $B_{k,I}$ for the restriction obtained
by replacing $b_k$ by $b_k\one_I$ for $I\subset[1,2]$. Write
$B_k^1 v=B_k(v,1)$, $B_k^2 w=B_k(1,w)$ and let $B_k^+$ denote the full
shell with angular density $|\omega|$ and radial factor one. Fix $N\in\mathbb N$
and set
$$
M=\|\omega\|_1,\quad \Delta_j=P_j-P_{j-1},\quad Q_{k,N}=P_{N-k}-P_{-k}.
$$
We use two estimates of Zeng \cite[Lemmas~2.6 and~2.3]{Z}, reversing the
frequency indexing. For $1<v<\infty$ and for $p_i,p$ as in \eqref{eq:indices}
with $p\ge1$, respectively, they read
\begin{align}
\|(Q_{k,N} f)_k\|_{L^v(\ell^2)}&\lesssim_v\sqrt{N+1}\|f\|_v,\label{u}\\
\left\|\sum_k B_k^+(|u_k|,|v_k|)\right\|_p
&\lesssim M\|(u_k)\|_{L^{p_1}(\ell^2)}
\|(v_k)\|_{L^{p_2}(\ell^2)}.\label{posit}
\end{align}

For \eqref{u}, Plancherel gives the $L^2$ bound since a fixed nonzero frequency
belongs to at most $N+O(1)$ of the supports. The $\ell^2$ norms of the
kernel and its gradient are bounded by $C|x|^{-n}$ and $C|x|^{-n-1}$,
independently of $N$, by summing the two families of dilates separately.
Normalize by $\sqrt{N+1}$ and apply the vector-valued Calder\'on--Zygmund theorem.

For \eqref{posit} fix a direction and set
$R_{k,a}w(x)=\int_1^2 w(x-2^ksa)\,ds/s$. It and its adjoint are dominated on nonnegative functions
by a constant times the one-dimensional directional maximal function $\M_a$, taking the identity if
$a=0$. The scalar and $\ell^2$ maximal estimates are uniform by rotation and Fubini. The vector
estimate is used with a direction fixed across $k$ before integrating in $\theta$. Also for $v>2$,
$$
\left\|\left(\sum_k R_{k,a}|u_k|^2\right)^{1/2}\right\|_v
\lesssim\|(u_k)\|_{L^v(\ell^2)}
$$
by dualizing in $L^{v/2}$ and taking the supremum of the adjoint averages. If $p=1$, translate to
the first input and use the vector maximal bound in direction $\theta_2-\theta_1$ on the second. At
this endpoint the spatial integral for the fixed direction is exactly
$\int\sum_k|u_k|R_{k,\theta_2-\theta_1}|v_k|$,
so sequence Cauchy--Schwarz followed by spatial H\"older uses only the two input exponents. If both
$p_i>2$, use Cauchy--Schwarz in $(k,s)$ and the last display. In the remaining case $p>1$, say
$p_1\le2$, one has $p_2,p'>2$. Pair with $w\in L^{p'}$, translate to the first input, apply
Cauchy--Schwarz in $s$ and then in $k$. The bound is the integral of
$$
(\sum|u_k|^2)^{1/2}
(\sum R_{k,\theta_2-\theta_1}|v_k|^2)^{1/2}
(\sup_k R_{k,-\theta_1}|w|^2)^{1/2}.
$$
H\"older and the preceding estimates finish the proof after integration in angle.

The triangular part of the frequency sum is estimated in Appendix~\ref{s:appendix}.
For $N>L$ we have
\begin{equation}\label{eq:tri}
\left\|\sum_k\left|\sum_{\nu=L+1}^N
(B_k^1 f_{\nu-k})(P_{\nu-k-L}-P_{-k})g\right|\right\|_p
\lesssim (N+1) M D .
\end{equation}
Taking absolute values separately for each summand of the inner sum would
discard the paraproduct structure used in that proof.

\begin{lemma}[One angular layer]\label{l:band}
Define
$$
H_{\mu,j}^1=(B_{\mu-j}^1 f_j)P_{j-L}g,\quad
H_{\mu,j}^2=(B_{\mu-j}^2 g_j)P_{j-L}f.
$$

For $N>L$ the increment with both inputs truncated at frequency $2^{N-k}$
has the decomposition
\begin{equation}\label{band}
B_k(P_{N-k}f,P_{N-k}g)=E_k+\sum_{\mu\le N}\sum_{i=1}^2 H_{\mu,\mu-k}^i,
\quad \left\|\sum_k|E_k|\right\|_p\lesssim (N+1)M D .
\end{equation}
Also $\|(\sum_j |H_{\mu,j}^i|^2)^{1/2}\|_p\lesssim M\min(1,2^\mu)D$.

Moreover, with the same profile $b_k$ throughout each shell,
\begin{equation}\label{eq:bandshort}
\left\|\left(\sum_k
\left[\V^2_{1\le t\le2} B_{k,[1,t)}(P_{N-k}f,P_{N-k}g)\right]^2\right)^{1/2}\right\|_p
\lesssim (N+1)MD .
\end{equation}
\end{lemma}
\begin{proof}
Write $v=P_{N-k}f$, $v_0=P_{-k}f$, $w=P_{N-k}g$ and $w_0=P_{-k}g$.
For any radial subinterval, subtract the two axis terms with coefficients
$w_0(x)$ and $v_0(x)$. Since the kernel has integral zero over that
subinterval, the remaining integral has integrand
$$
[v(x-y)-v_0(x)][w(x-z)-w_0(x)]
$$
against the shell measure in the physical variables. For any partition,
the sum of the absolute increments of this remainder is at most the
integral of the absolute product against the positive shell measure.

For $a\ge0$ and $|y|\le2^{k+1}$,
$$
|f_{-k-a}(x-y)-f_{-k-a}(x)|
\lesssim 2^{-a}\M f_{-k-a}(x).
$$
Indeed, choose a Schwartz function $\varphi$ whose Fourier transform is one
on $1/2\le|\xi|\le2$. For $R=2^{k+a}$ write $\varphi_R(x)=R^{-n}\varphi(x/R)$.
Since $|y|\le2R$, the mean value theorem gives
$$
|\varphi_R(x-y-z)-\varphi_R(x-z)|
\lesssim |y| R^{-n-1}(1+|x-z|/R)^{-n-1}.
$$
Since $f_{-k-a}=\varphi_R*f_{-k-a}$, integration against $|f_{-k-a}(z)|$
and summation over concentric annuli give the bound with $|y|/R\le 2^{1-a}$.
Consequently
$$
\begin{aligned}
|v(x-y)-v_0(x)|&\le |Q_{k,N} f(x-y)|+C D_k f(x),\\
D_k f(x)&=\sum_{a\ge0}2^{-a}\M f_{-k-a}(x),\\
\|(D_k f)_k\|_{L^{p_1}(\ell^2)}&\lesssim
\sum_{a\ge0}2^{-a}\|f\|_{p_1}\lesssim\|f\|_{p_1}.
\end{aligned}
$$
The last bound follows from the vector maximal and Littlewood--Paley
inequalities. Apply the corresponding bound to $w-w_0$. For the product of
the two band terms, \eqref{posit} and \eqref{u} give
$$
\left\|\sum_k B_k^+(|Q_{k,N}f|,|Q_{k,N}g|)\right\|_p
\lesssim M\sqrt{N+1}\|f\|_{p_1}\sqrt{N+1}\|g\|_{p_2}.
$$
In a mixed term one uses, for instance,
$$
\left\|\sum_k D_k g\,B_k^+(|Q_{k,N}f|,1)\right\|_p
\le \|(D_k g)_k\|_{L^{p_2}(\ell^2)}
\|(B_k^+(|Q_{k,N}f|,1))_k\|_{L^{p_1}(\ell^2)}
\lesssim M\sqrt{N+1}D .
$$
To bound the second factor, integrate the directional maximal
estimate against $|\omega|$ and apply \eqref{u}. Interchanging the two coordinate blocks gives
the other mixed term. The product $D_k f\,D_k g$ is summable by
Cauchy--Schwarz in $k$ with bound $CD$ before multiplication by the shell mass.
This bounds the sum in $k$ of the total variations of the remainders.

For the first axis term, expand $v=\sum_{\mu\le N}f_{\mu-k}$. Write
$V_{k,\mu}=\V^1_{1\le t\le2} B_{k,[1,t)}(f_{\mu-k},1)$.
We have
$$
\|(V_{k,\mu})_k\|_{L^{p_1}(\ell^2)}
\lesssim M\min(1,2^\mu)\|f\|_{p_1}.
$$
For $\mu>0$ use the positive integral and the directional maximal
inequality. For $\mu\le0$ subtract $f_{\mu-k}(x)$ on every subinterval
of a partition and apply the preceding translation estimate with $a=-\mu$.
Since $\sup_k|P_{-k}g|\lesssim\M g$, the sum of these bounds over $\mu\le N$
and its counterpart for the second axis prove \eqref{eq:bandshort}.
Using $P_{\mu-k-L}g$ in place of $P_{-k}g$ gives the asserted square
function bound for $H^1_{\mu,j}$, and likewise for $H^2_{\mu,j}$.

It remains to estimate the error in making this replacement for the
full shell. For $\mu\le L$ the difference of the two low passes consists
of $L-\mu$ blocks. By Cauchy--Schwarz in $k$ and the last estimate the
$L^p$ norm of the absolute sum of these errors is bounded by
$$
C MD\sum_{\mu\le L}(L-\mu)\min(1,2^\mu)\lesssim MD .
$$
For $L<\mu\le N$, sum first over $\mu$ at fixed $k$. Up to sign the
result is the inner sum in \eqref{eq:tri}. The second axis uses the
same inequality after interchanging the inputs and reflecting the
kernel by $(y,z)\mapsto(z,y)$. This proves \eqref{band}.
\end{proof}

\subsection{From a single layer to the full kernel}\label{s:upper}
For a bounded mean-zero $\omega$ denote by $T^{h,\omega}$ the family
in \eqref{eq:kernel} with angular function $\omega$.
By telescoping the product of the two low passes, the difference
$B_k(f,g)-B_k(P_{N-k}f,P_{N-k}g)$ equals
$$
\sum_{\mu>N}\left[B_k(f_j,P_j g)+B_k(P_{j-1}f,g_j)\right],\quad j=\mu-k .
$$
For each $\mu$ expand the lower input into blocks. Apply \eqref{e:comp} to comparable frequencies,
and \eqref{e:diff} with the appropriate orientation to the rest. In the transposed term the lower
sum starts at gap one. In both terms the gaps at least $L$ leave exactly $H_{\mu,j}^1,H_{\mu,j}^2$.
The absolute sum over $k$ of all other contributions has $L^p$ norm at most
$C2^{-c\mu}\|\omega\|_\infty D$ by the bounded angular case of Lemma~\ref{l:sep}. By \eqref{e:axis}
each axis square function has the same bound. By \eqref{e:cells} and \eqref{eq:chainshort},
the $L^p$ norm of the short square variation of this difference is at
most $C2^{-cN}\|\omega\|_\infty D$. After decreasing $c>0$ if necessary,
the estimates for the two frequency ranges give
\begin{align}
B_k(f,g)&=E'_k+\sum_{\mu\in\Z}\sum_{i=1}^2 H^i_{\mu,\mu-k},
\label{eq:layeridentity}\\
\left\|\sum_k |E'_k|\right\|_p+
\left\|\left(\sum_k(\V^2_{[2^k,2^{k+1}]}T^{h,\omega}(f,g))^2\right)^{1/2}\right\|_p
&\lesssim D\left[(N+1)M+2^{-cN}\|\omega\|_\infty\right],
\label{eq:layerbounds}\\
\left\|\left(\sum_j|H^i_{\mu,j}|^2\right)^{1/2}\right\|_p
&\lesssim D\,d_\mu(\omega,N),\label{eq:layeraxis}
\end{align}
where $M=\|\omega\|_1$ and
$$
d_\mu(\omega,N)=\begin{cases}
\min(1,2^\mu)\|\omega\|_1,&\mu\le N,\\
2^{-c\mu}\|\omega\|_\infty,&\mu>N .
\end{cases}
$$

Write $C^i_{\mu,t}(\omega)$ for \eqref{eq:compensate} formed with these
axis terms. For fixed $\mu\ne0$ and a finite sequence of $j$'s, let
$S_b=\sum_{j\le b}H_{\mu,j}^i$ and $a=-t+\min(\mu,0)$. Then
$$
C_{\mu,t}^i(\omega)=\op{sgn}(\mu)(S_{a+|\mu|}-S_a).
$$
Reversing the order of the thresholds preserves variation. By the support
calculation following \eqref{eq:shellsums}, Lemma~\ref{l:window} gives
\begin{equation}\label{eq:layerwindow}
\|\V^2_t C^i_{\mu,t}(\omega)\|_p\lesssim D\Lambda(|\mu|)d_\mu(\omega,N).
\end{equation}
For $\mu=0$ the sum is empty. For an infinite sequence one first
restricts to finitely many $j$ and then applies Fatou on finite sets
of thresholds. Since $\Lambda$ is increasing and
$\Lambda(\mu)2^{-c\mu/2}$ is bounded for $\mu>0$, we have
\begin{equation}\label{cost}
\sum_{\mu}\Lambda(|\mu|)d_\mu(\omega,N)
\lesssim (N+1)\Lambda(N)\|\omega\|_1+2^{-cN/2}\|\omega\|_\infty .
\end{equation}

We next verify absolute integrability in \eqref{eq:axes} for $L\log L$ data.
Suppose $\|\Omega\|_{L\log L}=1$. All the normalizations below omit the
zero kernel. The modular of a normalized density is at most one by Fatou's
lemma along a decreasing sequence of admissible scales.
Set $E_0=\{|\Omega|\le1\}$, $E_l=\{2^{l-1}<|\Omega|\le2^l\}$ for $l\ge1$
and $a_l=\int_{E_l}|\Omega|\dd\sigma$. Subtract the spherical mean of
$\Omega\one_{E_l}$ to obtain $\omega_l$. Since $\Omega$ has mean zero,
$$
\Omega=\sum_l\omega_l\text{ in }L^1,\quad
\|\omega_l\|_1\le2a_l,\quad \|\omega_l\|_\infty\le 2^{l+1},
\quad \sum_l(l+1)a_l\lesssim1 .
$$

Write $F_{i,l}$ for the function $F_i$ in \eqref{eq:axes} corresponding
to $\omega_l$. By the choice of phase in Section~\ref{s:axes}, the
Fourier estimate \eqref{e:fourier} and cancellation at zero,
$$
\begin{aligned}
\int_0^\infty |F_{i,l}(s,e)|\,\frac{ds}{s}
&\lesssim a_l+\sum_{k\ge0}\min\{a_l,2^{l-k/4}\}\\
&\lesssim (l+1)a_l+2^{-l}.
\end{aligned}
$$
Here we split the sum at $8(l+1)$. The bound is summable over $l$ and
uniform in $e$. On each compact frequency annulus the same estimate
holds after rescaling the radial variable by $|\xi|$.

\begin{proof}[Quadratic upper bound in Theorem~\ref{t:sharp}]
Let $h=1$ and assume \eqref{eq:zeroaxes}. Normalize
$\|\Omega\|_{\Phi_*}=1$ and use the same mean-corrected layers.
The ratio $\Phi_*(u)/u$ is comparable to $(l+1)\Lambda(l+1)$ on
$2^{l-1}<u\le2^l$, $l\ge1$. Hence
$\sum_{l\ge0}(l+1)\Lambda(l+1)a_l\lesssim1$.
Choose $C_*>L+1$ with $c C_*/2\ge2$, define $N_l=\lceil C_*(l+1)\rceil$
and write $d_{\mu,l}=d_\mu(\omega_l,N_l)$. Then \eqref{cost} gives
\begin{equation}\label{eq:layerabs}
\sum_{l,\mu}\Lambda(|\mu|)d_{\mu,l}
\lesssim \sum_{l\ge0}\left[(l+1)\Lambda(l+1)a_l+2^{-l}\right]\lesssim1 .
\end{equation}
The remainders and the short square functions are summable in $L^p$
by \eqref{eq:layerbounds}.

The individual layers need not satisfy \eqref{eq:zeroaxes}.
For fixed $j$, however, the preceding bounds on $F_{1,l}$ justify
Fourier inversion and absolute summation against $|\widehat f_j|$, so
$$
\sum_l\sum_\mu H^1_{\mu,j}(\omega_l)
=P_{j-L}g\,\mathcal F^{-1}\!\left[
m_1(\xi/|\xi|)\widehat f_j(\xi)\right]=0 .
$$

The corresponding sum with the inputs interchanged also vanishes.
We now use the same reference coefficient $\one_{\{j\le-t\}}$ in
\eqref{eq:compensate} for every $l$ and $\mu$. For fixed integers $s<t$,
Cauchy--Schwarz and \eqref{eq:layeraxis} give
$$
\begin{aligned}
\sum_{l,\mu}\left\|\sum_{s\le-j<t}
|H^i_{\mu,j}(\omega_l)|\right\|_p
&\lesssim \sqrt{t-s}\,D\sum_{l,\mu} d_{\mu,l}<\infty,\\
\sum_{l,\mu}\left\|\sum_{s\le\mu-j<t}
|H^i_{\mu,j}(\omega_l)|\right\|_p
&\lesssim \sqrt{t-s}\,D\sum_{l,\mu} d_{\mu,l}<\infty.
\end{aligned}
$$
We can therefore sum the differences $C^i_{\mu,s}(\omega_l)-C^i_{\mu,t}(\omega_l)$
first over $l,\mu$ in the terms with $s\le-j<t$. These terms cancel.
The other terms, together with the remainders in \eqref{eq:layeridentity},
give exactly the increment over $2^s\le|u|<2^t$, by $L^1$ convergence
of the angular series on finite shells.

To bound all increments simultaneously, we subtract the value at the
integer threshold zero from every window. By \eqref{eq:layerwindow} and
\eqref{eq:layerabs},
$$
\sum_{l,\mu,i}\left\|\sup_{t\in\Z}
|C^i_{\mu,t}(\omega_l)-C^i_{\mu,0}(\omega_l)|\right\|_p
\le\sum_{l,\mu,i}\|\V^2_t C^i_{\mu,t}(\omega_l)\|_p\lesssim D .
$$
This series of paths converges absolutely and uniformly in $t$ almost
everywhere. Taking variation first on finite sets of integer thresholds
and then exhausting $\Z$ gives the long estimate. Applying
\eqref{eq:split} proves the result for Schwartz functions.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{t:radial} for $L\log L$ data]
Assume \eqref{eq:zeroproj} and suppose $\|\Omega\|_{L\log L}=1$.
For conditional expectations use the probability measure
$d\rho=d\sigma/\sigma(\Sph)$. Write $\mathcal E_i$ for conditional
expectation given $\theta_i$ and $\mathcal E_u$ for conditional expectation
given $u=|\theta_1|^2$. Given $u$, the two unit directions are independent
and uniform, including independent signs for $n=1$. Thus
$$
\mathcal E_1\mathcal E_2=\mathcal E_2\mathcal E_1=\mathcal E_u,\quad
\mathcal P=(I-\mathcal E_1)(I-\mathcal E_2),\quad \mathcal E_i\mathcal P=0.
$$
Since \eqref{eq:zeroproj} means $\mathcal E_i\Omega=0$ for $i=1,2$,
we now decompose $\Omega$ into $\omega_l=\mathcal P(\Omega\one_{E_l})$.
The series converges to $\mathcal P\Omega=\Omega$ in $L^1$ and each layer
has both projections zero. The norm of $\mathcal P$ on $L^1$ and
$L^\infty$ is at most four. Thus $\|\omega_l\|_1\le4a_l$ and
$\|\omega_l\|_\infty\le4\cdot2^l$.

For every $h$ all axis terms in \eqref{eq:layeridentity} now vanish
separately. Taking the same $N_l$ as above, we obtain from
\eqref{eq:layerbounds} and \eqref{eq:split}
$$
\|\V^2(T^h(f,g))\|_p
\lesssim D\sum_{l\ge0}\left[(l+1)a_l+2^{-l}\right]\lesssim D .
$$
For Schwartz data the sum is identified by convergence in angle on
finite annuli, followed by exhaustion of the radii.
\end{proof}

\subsection{Extension to the full input spaces}\label{s:finite}
Let $\lambda$ be a finite angular measure and $p\ge1$. Write $J_{a,b}$
for the integral in \eqref{eq:inc} with $|f|,|g|$, $h=1$ and $d|\lambda|$
in place of $\Omega\,d\sigma$. For $0<a<b<\infty$, Minkowski's and
H\"older's inequalities give
$$
\|J_{a,b}\|_p\le\log(b/a)\|\lambda\|_{\rm TV}D .
$$
To treat the tail on $B(0,R)$, fix $\theta$ and suppose first that
$|\theta_1|\ge1/\sqrt2$. For each $y$ the set of $s\in[1,2]$ such that
$y+2^ks\theta_1\in B(0,R)$ has length at most $\min(1,2R/(2^k|\theta_1|))$.
Thus
$$
\int_{B(0,R)}\int_1^2 |f(x-2^ks\theta_1)|^{p_1}\,ds\,dx
\le C\min(1,R2^{-k})\|f\|_{p_1}^{p_1}.
$$
Apply H\"older in $(x,s)$ with exponents $p_1,p_2,p'$ using the trivial
translation bound for $g$. If $|\theta_1|<1/\sqrt2$, the same length
estimate applies to $g$ since $|\theta_2|>1/\sqrt2$. Integrating in $\theta$
gives, for $k\ge0$,
$$
\|J_{2^k,2^{k+1}}\|_{L^1(B(0,R))}
\lesssim_R 2^{-k\min(1/p_1,1/p_2)}\|\lambda\|_{\rm TV}D .
$$
Summation and exhaustion by balls prove absolute convergence at infinity.

Choose Borel representatives of the inputs. By Tonelli's theorem, changing
either input on a null set leaves the integral unchanged almost everywhere
on every dyadic shell, even for singular $\lambda$. The paths are therefore
defined and locally absolutely continuous almost everywhere. As in
Section~\ref{s:extension}, approximate both inputs by Schwartz functions,
pass to a diagonal subsequence on rational increments and apply Fatou's
lemma. Continuity then gives the variation over all radii.

For mean-zero $L\log L$ densities the absolute convergence in \eqref{eq:axes}
proved in Section~\ref{s:upper} justifies the tests of Section~\ref{s:axistest}.
The tail estimate alone does not imply this convergence. For example,
$\delta_{(e_1,0)}-\delta_{(0,e_1)}$ has total mass zero but gives
$F_1(s,e_1)=e^{-2\pi i s}-1$. We verify the required Fourier bounds for
measures satisfying \eqref{eq:cap} in Section~\ref{s:frost}.

This proves Theorem~\ref{t:sharp}(i) and the upper estimate of
Theorem~\ref{t:radial} in the Banach range, with necessity given by
Proposition~\ref{l:obstruction} and Fourier uniqueness.
If $\Phi_*(t)\le C\Phi(t)$ for $t\ge T$, then for
$\|\Omega\|_\Phi=1$,
$$
\int_{\Sph}\Phi_*(|\Omega|)\dd\sigma
\le\sigma(\Sph)\Phi_*(T)+C .
$$
By convexity and $\Phi_*(0)=0$ this gives the required norm embedding.
The strong bound implies the weak bound. This proves sufficiency in
Theorem~\ref{t:sharp}(ii).

\begin{corollary}\label{cor:banach}
For $p\ge1$, $2<r<\infty$ and arbitrary mean-zero $\Omega\in L\log L$,
$$
\sup_{\|h\|_\infty\le1}\|\V^r(T^h(f,g))\|_p
\lesssim_{n,p_1,p_2}\mathcal L(r)\|\Omega\|_{L\log L}D.
$$
The dependence on $r$ is sharp as $r\downarrow2$.
\end{corollary}
\begin{proof}
For a bounded mean-zero layer $\omega$ use \eqref{eq:layeridentity} with
\eqref{eq:layerbounds} and \eqref{eq:layeraxis}. At fixed $\mu$, apply
\eqref{eq:annular} to the two axis sums on a finite set of shells as in
Section~\ref{s:power}. Their long $r$-variation is bounded in $L^p$ by
$$
C\mathcal L(r)D\sum_\mu d_\mu(\omega,N)
\lesssim\mathcal L(r)D
\left((N+1)\|\omega\|_1+2^{-cN}\|\omega\|_\infty\right).
$$
The absolute remainder and the short square variation obey the same
bound since $\mathcal L(r)\ge1$. Here neither the common reference cutoff
nor the window estimate is needed. For $\|\Omega\|_{L\log L}=1$, use
the mean-corrected layers of Section~\ref{s:upper} with
$N_l=\lceil C_*(l+1)\rceil$. Minkowski and
$\sum_l((l+1)a_l+2^{-l})\lesssim1$ give the bound for every partial sum of layers,
with the same constant. For Schwartz inputs the increments on any fixed finite set of
positive radii converge by $L^1$ convergence in angle. Take the maximum over the
chains in that set, apply Fatou, and exhaust the positive rational radii.
Section~\ref{s:finite} gives the full path estimate for general inputs.
The smooth kernel $\Omega(\theta)=(\theta_1)_1$
and Proposition~\ref{l:obstruction} prove sharpness.
\end{proof}

\subsection{Necessity of the angular growth condition}\label{s:lower}
We prove the converse in Theorem~\ref{t:sharp}(ii).
Until the end of this section we use $d\rho$ both in the operator
and in the axis tests. This divides both by $\sigma(\Sph)$, and
changes the Luxemburg norms by at most dimensional factors.

Write $t=|\theta_1|^2$ and $v=t(1-t)$. For a bounded mean-zero
density depending only on $v$, \eqref{eq:cos} and symmetry under
interchange of the blocks give
\begin{equation}\label{eq:moment}
m_1(e)=m_2(e)=a(\Omega)=-\frac14\int_{\Sph}\Omega\log v\dd\rho .
\end{equation}
Under $d\rho$ the variable $t$ has the symmetric beta density
$c_\alpha t^{\alpha-1}(1-t)^{\alpha-1}$ with $\alpha=n/2$.
Let $\Omega_0=v-\int v\dd\rho$. Differentiating the mean of $v$ with
respect to the beta parameter gives
$$
\operatorname{Cov}_\alpha(v,\log v)
=\frac{d}{d\alpha}\frac{\alpha}{2(2\alpha+1)}
=\frac1{2(2\alpha+1)^2},\quad
a_0=a(\Omega_0)=-\frac1{8(n+1)^2}.
$$
Locally in $\alpha$ the differentiated density is dominated by a
constant times $v^{\alpha/2-1}(1+|\log v|)$.

We cancel $a_0$ by adding a multiple of a centered indicator. For $B>0$ set
$$
G_B=\{v<e^{-B}\},\quad \alpha_B=\rho(G_B),\quad
b_B=\alpha_B^{-1}\one_{G_B}-1 .
$$
By the beta density, $\alpha_B\sim e^{-nB/2}$ and
$$
\frac1{\alpha_B}\int_{G_B}(-\log v-B)\dd\rho
=\int_0^\infty\frac{\alpha_{B+s}}{\alpha_B}\dd s
\lesssim\int_0^\infty e^{-ns/2}\dd s .
$$
Hence $a(b_B)=B/4+O(1)$. Choose $B_0$ so that $a(b_B)\ge B/8$ for
$B\ge B_0$ and define $\psi_B=b_B/a(b_B)$. Both axes of $\psi_B$
have value one. Since $|\psi_B|\lesssim B^{-1}(1+\alpha_B^{-1}\one_{G_B})$,
$$
\int_{\Sph}|\psi_B|\log(e+|\psi_B|)\dd\rho
\lesssim B^{-1}+B^{-1}\log(e+C/(B\alpha_B))\lesssim 1 .
$$
In particular,
\begin{equation}\label{eq:psi}
\|\psi_B\|_1\lesssim B^{-1},\quad
\|\psi_B\|_{L\log L}\lesssim1,\quad
\|\psi_B\|_\infty\lesssim e^{nB/2}.
\end{equation}
The corrected kernel $\Omega_B=\Omega_0-a_0\psi_B$ satisfies
\eqref{eq:zeroaxes}, is bounded for each $B$, and converges in $L^1$
to $\Omega_0$ with uniformly bounded $L\log L$ norms.

\paragraph*{Quantitative lower bound.}\label{s:qbound}
For $B$ sufficiently large choose
$$
m=\lfloor(\log_2 B)/3\rfloor,\quad N=2^m,\quad D_0=16m .
$$

Use the input in Proposition~\ref{l:obstruction} with $\tau=0$,
$K=D_0$ and angular density $\Omega_B$. In the Gaussian model
\eqref{eq:model}, let $Y_l$ be the resulting path and set
$X_l=a_0N^{-1/2}\sum_{j\le l}Z_j$ with the same $Z_j$.
For $\Omega_0$ the error relative to $a_0\one_{\{j\le l\}}$ in the
coefficient of $Z_j/\sqrt N$ is bounded by
$$
\int_0^{2^{-D_0}} |F_1^{\Omega_0}(s,e)|\,\frac{ds}{s}
+\int_{2^{D_0}}^\infty |F_1^{\Omega_0}(s,e)|\,\frac{ds}{s}
\lesssim 2^{-D_0}+2^{-D_0/4},
$$
where $F_1^{\Omega_0}$ denotes the transform for $\Omega_0$.
We used mean zero at small radii and \eqref{e:fourier} with the phase
removed on large shells. For $\Omega_B-\Omega_0$ the coefficient is
bounded by $\|\Omega_B-\Omega_0\|_1\log(t_0/t_l)\lesssim ND_0/B$.
Since $\E|N^{-1/2}\sum_j c_j Z_j|^2=2N^{-1}\sum_j |c_j|^2$ and
$N^3\le B<8N^3$,
\begin{equation}\label{eq:gausserr}
\begin{aligned}
\E\V^2(Y-X)
&\le 2\left(\sum_{l=0}^N \E|Y_l-X_l|^2\right)^{1/2}\\
&\lesssim\sqrt{N+1}(2^{-D_0/4}+ND_0/B)
\lesssim N^{-7/2}+mN^{-3/2}.
\end{aligned}
\end{equation}

Project $X$ onto the real direction of $a_0$.
By Lemma~\ref{l:gauss}, $\V^2(X)$ exceeds $c|a_0|\sqrt{\log m}$
with probability tending to one. Since $\sqrt{\log m}\sim\Lambda(B)$,
Markov's inequality for the error gives
$\mathbb P(\V^2(Y)>c'\Lambda(B))\ge 1/2$ for large $B$.

Assume \eqref{eq:orweak}. In \eqref{eq:weaktest} take $r=2$ and
$C_2=C_\Phi\|\Omega_B\|_\Phi$. Rotational invariance and Jensen's
inequality, as in Proposition~\ref{l:obstruction}, give
$\E\|f\|_{p_1}^p\lesssim1$ uniformly in $B$. Integrating the preceding
probability bound over the unit ball therefore gives
\begin{equation}\label{necessary}
\Lambda(B)\lesssim C_\Phi\|\Omega_B\|_\Phi
\lesssim_\Phi 1+\frac{1}{B\alpha_B\Phi^{-1}(1/\alpha_B)} .
\end{equation}
The second bound follows from $\|\one_{G_B}\|_\Phi=1/\Phi^{-1}(1/\alpha_B)$ and the uniform bound on
the background term.
Since $\alpha_B$ varies continuously and strictly down to zero, $x=1/\alpha_B$ covers all
sufficiently large values. Absorbing the constant in \eqref{necessary} gives
$$
\Phi^{-1}(x)\lesssim_\Phi
\frac{x}{\log x\sqrt{\log\log\log x}}.
$$
Taking $x=\Phi(t)$ and using $\Phi(t)\gtrsim t$ for large $t$, we obtain
$\Phi(t)\gtrsim\Phi_*(t)$. This proves Theorem~\ref{t:sharp}(ii).

\subsection{Failure for a single kernel}\label{s:single}
We prove Theorem~\ref{t:sharp}(iii) by superposing the kernels in
\eqref{eq:psi}. For a mean-zero $u\in L\log L(d\rho)$ depending only on
$v$, formula \eqref{eq:moment} still holds. Indeed
$\int v^{-c}\dd\rho<\infty$ for $0<c<n/2$, so the logarithmic moment
defines a continuous functional on $L\log L$. In the regularization in
Section~\ref{s:example}, the absolute logarithmic factor averaged over
directions given $t$ is bounded by $C_n+|\log v|$. This gives the
integrable majorant $|u|(C_n+|\log v|)$ with respect to $d\rho$.
The radial integrability required to pass to the limit follows from
Section~\ref{s:upper}.

For integers $a\ge1$ define the following parameters recursively, starting
with $B_0$ as in \eqref{eq:psi}.
$$
\begin{aligned}
m_a&=\lceil\exp(16^a)\rceil,\quad N_a=2^{m_a},\\
D_a&=\lceil16(m_a+nB_{a-1}+1)\rceil,\quad B_a=(N_aD_a)^4.
\end{aligned}
$$
Then $B_a$ increases to infinity. Let
$$
\Psi=\psi_{B_0}-\sum_{a\ge1}2^{-a}\psi_{B_a}.
$$
The series converges in $L\log L$ by summability of the Luxemburg norms. Both axis values vanish by
the continuity of the logarithmic moment and $\sum_{a\ge1}2^{-a}=1$.
For the $a$th test write
$$
P^{(a)}=\psi_{B_0}-\sum_{j=1}^{a-1}2^{-j}\psi_{B_j},\quad
R^{(a)}=\Psi-P^{(a)} .
$$
By \eqref{eq:psi}, the two axis values of $P^{(a)}$ are $2^{1-a}$ and
$$
\|P^{(a)}\|_\infty\lesssim e^{nB_{a-1}/2},\quad
\|R^{(a)}\|_1\lesssim 2^{1-a}/B_a .
$$
In \eqref{eq:model} take $N=N_a$, $K=D_a$ and $\tau=0$.
Apply the coefficient estimate in \eqref{eq:gausserr} with $P^{(a)}$
in place of $\Omega_0$ and $R^{(a)}$ in place of the perturbation.
The expected quadratic variation of the difference from the Gaussian
walk of amplitude $2^{1-a}$ is bounded by
$$
C\sqrt{N_a+1}\left(e^{nB_{a-1}/2}2^{-D_a/4}
+2^{1-a}N_aD_a/B_a\right)=o(1).
$$

Indeed, the definitions of $D_a$ and $B_a$ bound the two terms,
respectively, by constant multiples of
$$
2^{-7m_a/2}e^{-(4\log2-1/2)nB_{a-1}},\quad
2^{1-a}N_a^{-5/2}D_a^{-3}.
$$
By Lemma~\ref{l:gauss} the variation of the walk exceeds
$c2^{1-a}\sqrt{\log m_a}$ with probability tending to one. Since
$2^{1-a}\sqrt{\log m_a}\ge2^{a+1}$, the bound \eqref{eq:weaktest}
cannot hold with finite $C_2$. The construction is independent of the
input exponents and the input moments are bounded uniformly in $a$ for
each fixed pair. Thus the same real kernel works for every pair in
\eqref{eq:indices} with $p\ge1$.

\begin{remark}
Fix one such pair. In the closed real subspace $X$ of $L\log L(d\rho)$
consisting of functions of $v$ with zero integral and zero logarithmic
moment, failure of weak type is residual. The space is closed by the
continuity of the moment and the boundedness of conditional expectation
given $v$. Every kernel in $X$ satisfies \eqref{eq:zeroaxes}.

For $u\in X$ let $F(u)$ be the supremum of weak $L^p$ output quasi-norms over smooth compactly
supported input pairs of norms at most one and finite sets of dyadic radii, taking variation over
all chains in each such set. This is lower semicontinuous. Indeed $L^1$ convergence in angle gives
convergence on all fixed finite increments for fixed bounded inputs, and strict superlevel measures
are lower semicontinuous by Fatou. It is homogeneous and satisfies a quasi-triangle inequality with
a fixed constant. If it were finite everywhere the closed sets $\{F\le j\}$ would cover $X$. Baire
gives a ball inside one of them. Taking differences with its center and rescaling would give
$F(u)\lesssim\|u\|_{L\log L}$ on $X$, contradicting the sequence $\Omega_B$. Thus some single $u\in
X$ has infinite weak-type operator norm. In fact each closed sublevel must have empty interior by
the same argument, so the failure set contains a dense $G_\delta$ in $X$.
\end{remark}

\subsection{Sharpness under vanishing coordinate projections}
To prove the remaining assertion of Theorem~\ref{t:radial}, we adapt
the equatorial test of Cen \cite[Section~2.2.2]{Cen}. Let
$\xi=(\theta_1)_1$, $\eta=(\theta_2)_1$ and, for small $\varepsilon>0$, set
$$
D_\varepsilon=\{\left\lvert|\xi|-|\eta|\right\rvert<\varepsilon,\ \min(|\xi|,|\eta|)>1/4\},
\quad \omega_\varepsilon=\op{sgn}(\xi\eta)\one_{D_\varepsilon}.
$$
Reflection in either block interchanges the positive and negative parts,
so the projections vanish. Moreover $\rho(D_\varepsilon)\sim\varepsilon$.
The upper bound follows from two equatorial strips. For the lower bound
take a chart about $(e_1,e_1)/\sqrt2$, where the tangential gradient of
$\xi-\eta$ is nonzero. This also applies for $n=1$.

Let $R$ be the largest dyadic number at most $1/(100\varepsilon)$.
Choose $\chi\in C_c^\infty(B(0,3))$ equal to one on $B(0,2)$ and take
$f_R(x)=e^{2\pi i x_1/\sqrt2}\chi(x/R)$ and $g_R=\overline{f_R}$,
with $\chi$ real. On $B(0,R)$ the increment from 1 to $R$ equals
$$
\int_{\Sph}\omega_\varepsilon(\theta)
\int_1^R e^{-2\pi i s(\xi-\eta)/\sqrt2}\,\frac{ds}{s}\dd\rho(\theta).
$$
On the positive part $|\xi-\eta|<\varepsilon$, so the inner real part
is at least $c\log R$. On the negative part $|\xi-\eta|\ge1/2$ and
integration by parts gives an absolute bound independent of $R$.
Both parts have measure $\rho(D_\varepsilon)/2$. Comparing the weak
norm on this ball with $\|f_R\|_{p_1}\|g_R\|_{p_2}\sim R^{n/p}$ gives
the necessary inequality
$$
\varepsilon\log(1/\varepsilon)\lesssim_\Phi
\|\omega_\varepsilon\|_\Phi
=\frac1{\Phi^{-1}(1/\rho(D_\varepsilon))}
\le\frac1{\Phi^{-1}(c/\varepsilon)} .
$$
As in the proof of \eqref{necessary}, inversion forces $\Phi(t)\gtrsim t\log t$
at infinity.

\paragraph*{Failure below one for logarithmic powers.}

Cen \cite[Corollary~1.2 and Remark~1.3]{Cen} gives a single kernel
belonging to every finite logarithmic power for which weak bounds fail
below one. For each prescribed $p<1$ we can also impose
\eqref{eq:zeroproj} by reflecting a diagonal example.

For $1/2<p<1$ choose $1<q_0<(2-1/p)^{-1}$. Set $\psi(u)=u^{-n/q_0}$ on $0<u<1/8$ and zero elsewhere.
Consider
$$
\Omega(\theta)=\psi(|\theta_1-\theta_2|)-\psi(|\theta_1+\theta_2|).
$$

This kernel is odd in each block. By the tube measure calculation in
Section~\ref{s:sharpq} it belongs to $L(\log L)^A$ for every finite $A\ge0$.
For the same test functions as in that section and $R<|x|<2R$ with
$R$ large, the first term gives $T_1(f,g)(x)\gtrsim R^{-n(2-1/q_0)}$
and the second vanishes. Consequently
$$
\|\V^2(T(f,g))\|_{p,\infty}\gtrsim
R^{n(1/p-2+1/q_0)}\longrightarrow\infty .
$$
Truncating both copies of $\psi$ at the same height $M\ge C R^{n/q_0}$
preserves this lower bound and both cancellations, so a uniform bound
also fails on bounded tests. This example does not determine the optimal
spatial range in Theorem~\ref{t:frost}. In a cap of radius $s$ centered
on the diagonal its absolute mass is comparable to $s^{2n-1-n/q_0}$,
by the same transverse coordinates and the $n-1$ tangential coordinates
along the diagonal. Thus \eqref{eq:cap} would require $n/q_0\le\delta$.

\section{Angular measures with a cap bound}\label{s:frost}
\subsection{Fourier estimates on a shell}
We prove Theorem~\ref{t:frost}. Write $d=2n$ and let $\lambda$ satisfy its cap condition. In
particular $\|\lambda\|_{\rm TV}\lesssim A$. The shell measure $\kappa_b$ is the image of
$b(s)\,ds/s\,d\lambda(\theta)$ under $(s,\theta)\mapsto s\theta$ for $1\le s<2$ and $|b|\le1$. Denote
its Fourier transform by $M_b$. For $R\ge2$ and a fixed smooth annular cutoff $\psi$ we have
\begin{align}
\max_{|\alpha|\le n+1}\sup_{|\zeta|\sim R}
|\partial^\alpha M_b(\zeta)|&\lesssim A R^{-(1-\delta)/2}\sqrt{\log(2R)},\label{f1}\\
\|M_b\psi(\cdot/R)\|_2&\lesssim A R^{\delta/2}.\label{f2}
\end{align}
For $\zeta=r e$ divide the line into unit cells and set
$a_j=|\lambda|\{\theta:j\le r e\cdot\theta<j+1\}$. We show, with $\alpha_0=1-\delta$,
$$
\sum_j a_j^2\lesssim A^2 r^{-\alpha_0}\log(2r)
\quad (r\ge 2).
$$
If $d\ge3$ the surface measure of each strip enlarged by $O(1/r)$ is $O(1/r)$ by the spherical
coordinate density. A maximal $1/r$-separated net on the strip thus has $O(r^{d-2})$ points, by
disjoint smaller caps. Hence $\max_j a_j\lesssim Ar^{-\alpha_0}$, while $\sum_j a_j\lesssim A$.

For $d=2$ set $u=e\cdot\theta$ and $h_0=1-|u|$. Only $O(1)$ unit cells meet $h_0\le 2/r$, and their
preimages lie on arcs of length $O(r^{-1/2})$, hence contribute $O(A^2r^{-\alpha_0})$ to the
squared mass sum. Group the remaining nonempty cells by the infimum of $h_0$ on the cell being in
$[H,2H)$, for dyadic $H$ between $1/r$ and 1. Within each cell $h_0\sim H$. Each preimage lies on a
bounded number of arcs of length $O(1/(r\sqrt H))$, while all arcs of this group together lie on a
bounded number of arcs of length $O(\sqrt H)$. These facts follow by writing $u=\cos\varphi$. The
maximum cell mass times the total group mass is bounded by
$C A^2(r\sqrt H)^{-\alpha_0}(\sqrt H)^{\alpha_0}=C A^2 r^{-\alpha_0}$.
There are $O(\log(2r))$ groups. Bounded frequencies are covered by the total variation bound.

For $B(s)=\one_{[1,2)}(s)b(s)s^{|\alpha|-1}$,
the differentiated multiplier satisfies
$$
\begin{aligned}
|\partial^\alpha M_b(re)|
&\lesssim\sum_j a_j\sup_{[j,j+1]}|\widehat B|\\
&\le\left(\sum_j a_j^2\right)^{1/2}
\left(\sum_j\sup_{[j,j+1]}|\widehat B|^2\right)^{1/2}.
\end{aligned}
$$
By the one-dimensional Sobolev inequality on the unit intervals and
Plancherel, the second factor is at most
$C(\|B\|_2+\|sB\|_2)\lesssim1$. This proves \eqref{f1}.

For $0<u\le1$ a ball of radius $u$ meets a radial interval of length
$O(u)$ and an angular cap of radius $O(u)$. Hence
$|\kappa_b|(B(x,u))\lesssim Au^{d-\delta}$ by \eqref{eq:cap}.
The same bound for $u>1$ follows from the total variation bound.
Set $\Psi_R(x)=R^d\check\psi(Rx)$. For $P>d$, summing first on
$|x-y|\le R^{-1}$ and then on dyadic annuli gives
$$
\begin{aligned}
|(\kappa_b*\Psi_R)(x)|
&\lesssim R^d\sum_{j\ge0}2^{-jP}|\kappa_b|(B(x,2^j/R))\\
&\lesssim AR^\delta\sum_{j\ge0}2^{-j(P-d+\delta)}\lesssim AR^\delta .
\end{aligned}
$$
Since $\|\kappa_b*\Psi_R\|_1\lesssim A$, interpolation and Plancherel
give \eqref{f2}. Both bounds for $1\le R\le2$ follow from the total
variation of $\kappa_b$ and the fixed support of the cutoff.

\subsection{Quadratic variation for angular measures}
For $m_R=M_b\psi(\cdot/R)$, \cite[Corollary~5.2]{GHS} and
\eqref{f1}--\eqref{f2} yield
$$
\|T_{m_R}\|_{L^2\times L^2\to L^1}
\lesssim A R^{-(1-2\delta)/4}(\log(2R))^{1/4}.
$$
Since $\delta<1/2$, we may absorb the logarithm into a smaller power
of decay. The estimate for an axis convolution uses \eqref{f1} alone.
The small-frequency and translation estimates in Lemma~\ref{l:sep}
require only mean zero and the total variation bound.
Taking $a=(1-2\delta)/8$, we use
$$
\min(2^{-a|\mu|},2^{\mu-b})\le 2^{-\eta(|\mu|+b)},\quad
\eta=\frac{a}{2+a}
$$
by combining the two estimates with weights $1-\eta$ and $\eta$.
For $p\ge1$, Minkowski's inequality permits integration of the shifted
square function bounds against $|\lambda|$, including $p=1$.
Keep $\lambda$ fixed and give the $L^2\times L^2\to L^1$ estimate
weight $\theta>0$. For $\theta$ sufficiently small the other input
reciprocals satisfy
$$
0<v_i=\frac{1/p_i-\theta/2}{1-\theta}<1,\quad
v_1+v_2=\frac{1/p-\theta}{1-\theta}\le1 .
$$
Thus \eqref{e:comp}--\eqref{e:axis} hold with $\|\Omega\|_q$ replaced
by $A$ and possibly a smaller decay exponent.

Randomization in the radial subdivision is still admissible because
multiplication by the signs preserves $|b|\le1$. This yields the bound
$C A D 2^{-c|\mu|}$ for the cell square function. To also gain decay
in the level $\ell$, use the reproducing kernels of the input blocks.
A shift of size $O(2^k)$ corresponds to $O(2^\mu)$ units at frequency
$2^j$, $j=\mu-k$. The Schwartz bounds with exponent $n+1$ give
$$
|A_{k,i}(f_j,P_jg)|
\lesssim A 2^{-\ell}(1+2^\mu)^{2n+2}\M f_j\,\M g,
\quad j=\mu-k .
$$

The factor $2^{-\ell}$ is the radial length of one normalized cell.
Taking the square sum in $i$ leaves $2^{-\ell/2}$. Apply the vector
maximal inequality in $j$ and combine this bound with the frequency
decay estimate. Giving the former weight $0<\beta<c/(2n+2+c)$ yields
$$
C A D\,2^{-\beta\ell/2}2^{-[c(1-\beta)-(2n+2)\beta]|\mu|}.
$$
Both series converge. Now \eqref{eq:chainshort} proves the short estimate.

The phase choice from Section~\ref{s:axes} applied to \eqref{f1} gives
absolute convergence of the axis integrals at infinity, uniformly in the
direction. Near zero use the mass cancellation. Proposition~\ref{l:obstruction}
and Fourier uniqueness therefore give both necessary conditions.
If \eqref{eq:zeroproj} holds, all axis convolutions vanish for every
profile. If $h=1$ and \eqref{eq:zeroaxes} holds, uniform convergence
on compact frequency annuli gives $\sum_\mu H^i_{\mu,j}=0$ at every
fixed $j$. The calculation following \eqref{eq:compensate} applies in
this case. The extension in Section~\ref{s:finite} proves the two estimates
for general inputs and completes the proof of Theorem~\ref{t:frost}.

\subsection{Examples of angular measures}
For an equispaced interval construction on the circle under a
fractional geometric condition see Dan, Qin and Xue
\cite[Proposition~4.1]{DQX}. Here the spacing will give the cap estimate
\eqref{eq:cap} and separate reflections will give \eqref{eq:zeroproj}.
Choose a bi-Lipschitz coordinate patch from a closed $(d-1)$-cube to the sphere, small enough that
its four images under the two independent block reflections are disjoint. Write $\alpha=1-\delta$,
$\ell_j=2^{-j^3}$ and $M_j=\lceil\ell_j^{-\alpha}\rceil$. On $[0,1]$ place $M_j$ intervals of length
$\ell_j$, centered on the equal subdivision of mesh $1/M_j$, starting at large $j$. Let $F_j$ be the
uniform probability density on their union. Any interval of length $r\le1$ has mass $\lesssim
r^\alpha$. For $r\le\ell_j$ use the density bound $1/(M_j\ell_j)$, otherwise use $C(r+1/M_j)$. The
function $F=\sum_{j\ge j_0}j^{-2}F_j$ belongs to $L^1$, but
$$
\int F\log(e+F)\ge j^{-2}\log\left(e+\frac{j^{-2}}{M_j\ell_j}\right)\longrightarrow\infty .
$$
Push $F(x_1)\,dx_1\,dx'$ forward from the cube, omitting $dx'$ if $d=2$. Here the chart is chosen
smooth with Jacobian bounded above and below. The cap exponent is $(d-2)+\alpha=d-1-\delta$. Apply
$(I-R_{1\#})(I-R_{2\#})$ to this measure, with $R_i$ the reflection of block $i$. The signed
projections vanish. The disjoint supports and the bounded chart Jacobian preserve failure of $L\log
L$. Replacing the one-dimensional factor by the equally weighted two-branch Cantor probability with
contraction $2^{-1/\alpha}<1/2$ gives a singular example. At the generation of length comparable to
$r$, an interval of length $r$ meets only boundedly many pieces of mass comparable to $r^\alpha$, as
required.

\appendix
\section{A vector-valued paraproduct estimate}\label{s:appendix}
We retain the notation of Section~\ref{s:band}. When $N>L$ both inputs
can be restricted to a band of width $N+O(1)$. The square function estimate
\eqref{u} then costs a factor of $\sqrt{N+1}$ on each input.
\begin{proof}[Proof of \eqref{eq:tri}]
Set $W_k=P_{N+3-k}-P_{-k-3}$, $F_k=B_k^1(W_k f)$ and $G_k=W_k g$.
By \eqref{u} with band width $N+6$, the directional maximal estimate and angular integration,
$$
\|(F_k)\|_{L^{p_1}(\ell^2)}\lesssim M\sqrt{N+1}\|f\|_{p_1},\quad
\|(G_k)\|_{L^{p_2}(\ell^2)}\lesssim\sqrt{N+1}\|g\|_{p_2}.
$$
The symbol of $W_k$ equals one on the supports of the first blocks and of the differences in the
second factor. In fact its plateau contains $2^{-k-2}\le|\xi|\le 2^{N+3-k}$. On the first blocks
$2^{\nu-k-1}\le|\xi|\le2^{\nu-k+1}$, and the second differences have $2^{-k}\le|\eta|\le2^{\nu-k-L+1}$.
Translation invariance gives commutation of $B_k^1$ with each Fourier projection. We insert $W_k$
into the \emph{difference} on the second input before separating its two terms. The expression
inside the modulus is exactly
$$
\Pi_k(F_k,G_k)-
[(P_{N-k}-P_{L-k})F_k]\,P_{-k}G_k,\quad
\Pi_k(u,v)=\sum_{L<\nu\le N}\Delta_{\nu-k}u\,P_{\nu-k-L}v.
$$

For the product term use the maximal bounds for both smooth projections
and Cauchy--Schwarz in $k$. It remains to show that
\begin{equation}\label{eq:vecpara}
\left\|\sum_k|\Pi_k(u_k,v_k)|\right\|_p
\lesssim\|(u_k)\|_{L^{p_1}(\ell^2)}\|(v_k)\|_{L^{p_2}(\ell^2)}
\end{equation}
uniformly in $N$ and the finite set of indices $k$.

Write $U=\|(u_k)\|_{\ell^2}$, $V=\|(v_k)\|_{\ell^2}$ and
$Y=\|(\Pi_k(u_k,v_k))\|_{\ell^1}$. Since $L=5$, the summands defining
$\Pi_k$ have annular Fourier supports. By \eqref{eq:synth} at $v=1$,
$$
\begin{aligned}
\|Y\|_1
&\lesssim\sum_k\left\|
\left(\sum_{L<\nu\le N}|\Delta_{\nu-k}u_k|^2\right)^{1/2}\M v_k
\right\|_1\\
&\lesssim\sum_k\|u_k\|_2\|v_k\|_2
\le\|U\|_2\|V\|_2 .
\end{aligned}
$$
Let $K_k$ denote the kernel of $\Pi_k$ in the two displacement variables.
By Cauchy--Schwarz in $k$, the norm of the diagonal kernel from
$\ell^2\times\ell^2$ to $\ell^1$ is bounded by the supremum of the
absolute values of its components. For $a=0,1$ and $P>2n+1$ the
Schwartz bounds for the two cutoffs give
$$
\sup_k|\nabla^a K_k(y,z)|
\le C_{P,L}\sum_{j\in\Z}2^{(2n+a)j}
(1+2^j(|y|+|z|))^{-P}
\lesssim (|y|+|z|)^{-2n-a}.
$$

For the weak $L^1(\ell^2)\times L^1(\ell^2)\to L^{1/2,\infty}(\ell^1)$
bound, normalize $\|U\|_1=\|V\|_1=1$ and decompose both vector inputs at
height $H$ using dyadic cubes. Denote the decompositions by
$u=u^g+\sum_Q b_Q$ and $v=v^g+\sum_P c_P$. Let $E$ be the union of
sufficiently large fixed dilates of the bad cubes and the set
$\{\M U+\M V>2H\}$. Then $|E|\lesssim H^{-1}$.
Since $\|u^g\|_{L^2(\ell^2)}+\|v^g\|_{L^2(\ell^2)}\lesssim H^{1/2}$,
the estimate just proved and Chebyshev's inequality give a bound
$C/H$ for the distribution function of the good pair at height $H^2$.

Write $\Pi$ for the diagonal vector operator. In $\Pi(b_Q,v)$ subtract
the kernel with the first input variable fixed at the center $c_Q$.
For $x\notin E$ and $d=|x-c_Q|$, the zero integral of $b_Q$ gives
$$
\begin{aligned}
\|\Pi(b_Q,v)(x)\|_{\ell^1}
&\lesssim\ell(Q)\|b_Q\|_{L^1(\ell^2)}
\int_{\R^n}\frac{V(z)}{(d+|x-z|)^{2n+1}}\dd z\\
&\lesssim H\ell(Q)d^{-n-1}\|b_Q\|_{L^1(\ell^2)} .
\end{aligned}
$$
The last line follows by summing over the ball of radius $d$ and the
successive doubled annuli, since $\M V(x)\le2H$. For $\Pi(u^g,c_P)$
the same gradient estimate in the second input and
$\|u^g\|_{L^\infty(\ell^2)}\lesssim H$ give the corresponding bound.
Integrating off $E$ and summing over bad cubes gives a total integral
bounded by $CH$. The series can first be restricted to finitely many bad
cubes and then passed to the limit by $L^1$ convergence of the inputs for
the finite smooth kernels. Hence $|\{Y>H^2\}|\lesssim H^{-1}$.

Fix $0<\beta<1/2$, $x\in Q$ and a large dimensional constant $c$.
Split the vector inputs on $cQ$ and its complement. Write $\Pi_0$ for
the term in which both inputs are restricted to $cQ$ and $\Pi_1$ for
the sum of the remaining terms. With
$A_Q=|Q|^{-2}\|U\one_{cQ}\|_1\|V\one_{cQ}\|_1$, the weak bound gives
$$
\frac1{|Q|}\int_Q\|\Pi_0(y)\|_{\ell^1}^\beta\dd y
\lesssim\int_0^\infty\beta s^{\beta-1}
\min\{1,(A_Q/s)^{1/2}\}\dd s
\lesssim_\beta A_Q^\beta .
$$
For $y\in Q$, subtract $\Pi_1(c_Q)$. On the region where the larger
of the two displacements from $c_Q$ is comparable to $2^j\ell(Q)$,
the first derivative bound gives
$C2^{-j}\M U(x)\M V(x)$ for the resulting integral. Summing over $j$
and using $|\|a\|^\beta-\|b\|^\beta|\le\|a-b\|^\beta$ gives
$$
\frac1{|Q|}\int_Q |Y(y)^\beta-\|\Pi_1(c_Q)\|_{\ell^1}^\beta|\dd y
\lesssim (\M U(x)\M V(x))^\beta .
$$
Replacing the constant by the average of $Y^\beta$ on $Q$ increases
this bound by at most a factor two. The Fefferman--Stein sharp function
inequality \cite[Theorem~5]{FSh} at $p/\beta>1$ now yields
$$
\|Y\|_p^\beta
\lesssim\|M^\#(Y^\beta)\|_{p/\beta}
\lesssim\left(\|U\|_{p_1}\|V\|_{p_2}\right)^\beta ,
$$
where $M^\#$ denotes the sharp maximal function. The initial
integrability follows for finite Schwartz data. This proves
\eqref{eq:vecpara}, including $p=1$. Applying it to $F_k,G_k$ and using
their two square function bounds gives \eqref{eq:tri}.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} The author used ChatGPT and Codex to explore proof strategies and
assist in drafting and checking parts of the mathematical arguments. After reviewing and verifying
the arguments in the final manuscript, the author takes full responsibility for its contents.

\end{document}